\documentclass[10pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem,booktabs,geometry,microtype,needspace}
\usepackage[numbers,square,sort]{natbib}
\newcommand{\EA}{\mathrm{EA}}
\newcommand{\Th}{\mathrm{Th}}
\newcommand{\Con}{\mathrm{Con}}
\newcommand{\Und}{\mathrm{Undec}}
\newcommand{\Nit}{\mathcal{N}}
\newcommand{\Cset}{\mathcal{C}}

\newcommand{\srel}{\prec_{\mathrm{rel}}}
\newcommand{\pione}{\Pi^0_1}
\newcommand{\rk}[1]{\lvert #1\rvert_{\pione}}
\newcommand{\Sent}{\mathrm{Sent}}
\newcommand{\Str}{\mathbf{Str}}
\newcommand{\sig}{\Sigma^0_1}
\newcommand{\Arit}{L_{\mathrm{A}}}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Nitescence Theorem: A Formal Resolution of the Incompleteness Paradox},pdfauthor={Xavier J. Régent},pdfsubject={Research article in mathematical logic}}
\hypersetup{pdfdisplaydoctitle=true,bookmarksnumbered=true}

\newtheorem{definition}{Definition}[section]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{axiom}{Axiom}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{proposition}{Proposition}[section]
\theoremstyle{definition}
\newtheorem{example}{Example}[section]
\newtheorem{remark}{Remark}[section]
\newtheorem{notation}{Notation}[section]
\newtheorem{openproblem}{Open Problem}[section]

\title{\textbf{The Nitescence Theorem} \\
\textit{A Formal Resolution of the Incompleteness Paradox}}

\author{Xavier J. Régent\\
{\small Independent Researcher, Toulouse, France}\\
{\small \href{mailto:xr@kerzu.org}{xr@kerzu.org} \quad
\href{https://orcid.org/0009-0005-9510-5335}{ORCID: 0009-0005-9510-5335}}}
\date{2027}

\begin{document}
\maketitle

\begin{abstract}
The Nitescence Theorem distinguishes the incompleteness of every theory in an effective progression from the undecidability of a fixed sentence relative to a particular theory. The distinction is formalised by a structural valuation with four statuses corresponding to provability, refutability, undecidability and inexpressibility. For a fixed effective presentation of a $\Sigma_1$-sound extension $S$ of elementary arithmetic, G\"odel's second incompleteness theorem and $\Sigma_1$-soundness together yield the independence of $\Con(S)$ from $S$. The operator $\Nit(S)=S+\Con(S)$ gives the least deductive extension proving this sentence and preserves $\Sigma_1$-soundness. Its iteration along the fixed system of notations below $\varepsilon_0$ yields a Turing--Feferman progression with strictly increasing theorem sets and strictly decreasing sets of undecided sentences. The consistency sentence of the effective union remains undecided at every stage. An exact criterion for strict growth of the $\pione$-ordinal is given in terms of a provable implication between consistency statements. A rigidity theorem further establishes that, for an incomplete target in a common language, preservation of every decision entails deductive inclusion. This result underlies the distinction between horizontal enrichment and vertical ascent, in which the source theory is refuted on its direct reading and its results are recovered under a specified reinterpretation with a strict gain in relevance.
\end{abstract}

\vspace{0.3cm}
\section{Introduction}

In 1931, G\"odel established two limitations on the deductive power of formal arithmetic~\citep{Godel1931}. Under the hypothesis of $\omega$-consistency, his first incompleteness theorem exhibits, for each system considered, a sentence that the system can neither prove nor refute. His second incompleteness theorem ($\mathrm{G2}$) identifies a specific sentence beyond the deductive reach of a consistent system, namely the arithmetical statement of its own consistency. In 1936, Rosser obtained the first incompleteness result under the weaker hypothesis of consistency~\citep{Rosser1936}. In the modern formulation, every consistent, recursively axiomatisable extension of Robinson arithmetic $Q$ is incomplete~\citep{Tarski1953}.

The first theorem asserts that for each such theory $S$ there exists a sentence undecidable in $S$. The fate of that sentence in an extension of $S$ is a separate matter. If $\varphi$ is undecidable in $S$, both $S+\varphi$ and $S+\neg\varphi$ are consistent. Each settles $\varphi$, and each is again incomplete. The \emph{incompleteness paradox} refers here to the coexistence of these two facts. Incompleteness persists under every admissible extension, while any given instance of undecidability admits a resolution in some extension.

G\"odel's second theorem provides a basis for a more specific construction. Once a presentation of $S$ is fixed, the arithmetisation of its proof relation determines the sentence $\Con(S)$. In 1939, Turing introduced ordinal logics to study the successive extension of formal systems~\citep{Turing1939}. In 1962, Feferman developed the theory of transfinite recursive progressions, including progressions based on consistency and on reflection principles~\citep{Feferman1962}. The distinction between a fixed progression and a path selected for a particular sentence is essential to their scope~\citep{FefermanSpector1962}.

\needspace{15\baselineskip}
\medskip
\noindent\textbf{The Nitescence Theorem.}
Let $S$ be a $\Sigma_1$-sound, recursively axiomatisable extension of elementary arithmetic with a fixed presentation. G\"odel's second theorem gives $S\nvdash\Con(S)$. Since $\neg\Con(S)$ is a false $\Sigma^0_1$ sentence, $\Sigma_1$-soundness gives $S\nvdash\neg\Con(S)$. Thus the presentation itself supplies a specific undecidable sentence. The least deductive extension of $S$ proving it is
\[
  \mathcal N(S)=S+\Con(S).
\]
This extension is again $\Sigma_1$-sound. Write $\Th(S)$ for the theorems of $S$ and $\Und(S)$ for its undecided sentences. The same sentence $\Con(S)$ witnesses both strict inclusions
\[
  \Th(S)\subsetneq\Th(\Nit(S)),\qquad
  \Und(\Nit(S))\subsetneq\Und(S).
\]
The consistency of $S$ has become a theorem of $\Nit(S)$. The consistency of $\Nit(S)$ is now undecidable in $\Nit(S)$. Theorems~\ref{thm:canonicity}--\ref{thm:nitescence-relevance} establish minimality, persistence under iteration and strict increase in structural relevance.

Two distinct problems arise from this formulation.

\medskip
\noindent\textbf{Problem A (canonical resolution).}
Determine the conditions under which an effective structure specifies an undecidable sentence whose resolution yields a strict gain in relevance, and under which the resulting operation can be iterated within the same class of structures.

\medskip
\noindent\textbf{Problem B (reach).}
Determine which sentences are settled by a progression fixed independently of them. In particular, distinguish the existence of an extension deciding a prescribed sentence from the existence of a stage of the fixed progression deciding it.

\begin{remark}[Why the problem has two parts]
\label{rem:problem-split}
For an arbitrary $\varphi\in\Und(S)$, at least one of the two extensions by $\varphi$ or $\neg\varphi$ preserves $\Sigma_1$-soundness whenever $S$ has that property (Lemma~\ref{lem:extension}). The existence proof need not select a branch. For the consistency sentence, the positive branch is specified uniformly. Along the fixed progression, $\Con(S_\alpha)$ is settled at stage $\alpha+1$, whereas the consistency sentence of the effective union remains undecided at every stage (Theorem~\ref{thm:scope}). Section~\ref{sec:relative} studies the least stage required by a prescribed sentence whenever such a stage exists.
\end{remark}

Relevance compares the arithmetical consequences, expressive resources and decisions of two structures (Definition~\ref{def:relevance-rel}). The numerical triplet of Definition~\ref{def:relevance} records aspects of that comparison. In particular, a new $\pione$ theorem need not suffice to establish a strict increase of the $\pione$-ordinal. In the setting of Beklemishev's analysis by iterated reflection~\citep{Beklemishev2003}, Theorem~\ref{thm:ordinal-test} identifies the additional implication required for that increase.

The structural principle is prior to its proof-theoretic realisation. It concerns the indexing of a datum's status by a framework, and the ordering of frameworks by relevance. The realisation makes the principle precise in one setting.
The proof-theoretic realisation developed here builds on the study of ordinal analysis and formal reductions~\citep{Schutte1977,Feferman1988}. Its structural interpretation requires a further distinction between a deductive extension, which preserves the theorems of its source, and a change of framework in which the source theory is refuted on its original reading.

\subsection{Sense is structural: the valuation is not a function of the expression}
\label{sec:sense}

The whole apparatus rests on one observation, which we state before anything technical because every later definition presupposes it.

\begin{proposition}[Frame-relativity of sense]
\label{prop:sense}
The structural valuation $V$ is a function of the pair $(S,\varphi)$ and not of~$\varphi$ alone. There exist a syntactic expression~$\sigma$ and structures $S_1,S_2$ with $V_{S_1}(\sigma)=\mathbf{T}$ and $V_{S_2}(\sigma)=\mathbf{F}$; and there exists an $S$ with $V_S(\sigma)=\mathbf{I}$. Consequently no structural status in the present sense attaches to~$\sigma$ in isolation.
\end{proposition}

\begin{proof}
Let $P$ be a fresh unary predicate symbol and let $\sigma$ be the expression $P(0)$. In the language of arithmetic expanded by~$P$, set $S_+=\EA+P(0)$ and $S_-=\EA+\neg P(0)$. Both are consistent, and
\[
V_{S_+}(\sigma)=\mathbf{T},
\qquad
V_{S_-}(\sigma)=\mathbf{F}.
\]
Relative to any structure $S_0$ whose language does not contain~$P$, $\sigma\notin\mathrm{Sent}(L_{S_0})$, so $V_{S_0}(\sigma)=\mathbf{I}$
by Definition~\ref{def:valuation}. In the expanded language with no axioms about $P$, both readings of $P(0)$ are realised by expansions of the standard model, so $V_S(\sigma)=\mathbf U$ in that case. Hence the valuation is a function of the pair and not of the expression.
\end{proof}

\needspace{11\baselineskip}
\begin{remark}[An informal illustration]
\label{rem:acoustic}
The formal witness above is deliberately thin; the phenomenon it isolates is not. Consider the expression $1+1=4$. Read in the
structure of the natural numbers with ordinary addition it is refutable. For two coherent plane sound waves of equal frequency and unit intensity travelling in the same direction, let the composition of intensities at relative phase $\theta$ be given by
\[
  I_1\mathbin{+_\theta} I_2=I_1+I_2+2\sqrt{I_1I_2}\cos\theta.
\]
If the operation denoted by $+$ is this composition at zero phase difference, the expression is verified. At the opposite phase $\theta=\pi$, the same composition law yields zero. The phase relation is part of the specification of the operation. Nothing here turns on the words having several senses: the expression is fixed, and what varies is the structure in which the symbols are the operations they are. We record this as illustration and not as proof, the structures involved not being among the effective theories of Definition~\ref{def:structure}.
\end{remark}

\begin{remark}[What this is and is not]
\label{rem:sense-not-semantics}
Three misreadings should be excluded, since each of them dissolves the point.

\emph{It is not semantic ambiguity of natural language.} Nothing here turns on words having several senses. The expression is fixed; what varies is the structure in which the symbols are the operations they are. This is structuralism in Bourbaki's sense~\citep{Bourbaki1950}: a statement is a statement \emph{about a structure}, and identity of syntactic form does not fix content.

\emph{It is not Platonism about a single intended model.} There is no privileged structure against which every occurrence of the inscription $1+1=4$ must be evaluated. Its evaluation presupposes a specification of the operation. In particular, the arithmetic use of $\mathbb N$ in the definition of soundness fixes the reference for that comparison.

\emph{It is not a claim about $\mathrm{PA}$.} Relative to $\mathrm{PA}$, $1+1=4$ is refutable and that is the end of it. The proposition concerns the valuation function itself, and observes that its first argument is not optional. An isolated datum has no structural value. The formal status $\mathbf U$ presupposes a specified structure in which the sentence is expressible and neither it nor its negation can be proved.
\end{remark}

\begin{remark}[Why the framework follows from this]
\label{rem:sense-consequence}
Proposition~\ref{prop:sense} is the reason the object of study is the structure rather than the sentence, and it fixes the shape of everything downstream. If status is conferred by structure, then comparing statuses requires comparing structures, which motivates the relevance relation; and resolving an unsettled status requires moving to another structure, which is ascension. Gödel's theorems then read not as a limitation on knowledge but as the statement that no sufficiently strong effective structure settles every datum it can express --- a fact about indexing, not a verdict about truth.
\end{remark}

The construction $S\mapsto S+\mathrm{Con}(S)$ is classical; the contribution developed here is its structural characterisation as canonical deductive enrichment, together with the relevance framework and its statement-relative extension.

\subsection{Motivating Example}

\begin{example}[Structural Ascension from PA]
	\label{ex:PA-ascension}
	Consider Peano Arithmetic $\mathrm{PA}$. By Gödel's Second
	Incompleteness Theorem,
	\[
	\mathrm{PA}\nvdash\mathrm{Con}(\mathrm{PA}),
	\]
	while, under the standing soundness assumptions,
	\[
	\mathrm{PA}\nvdash\neg\mathrm{Con}(\mathrm{PA}).
	\]
	Hence
	\[
	V_{\mathrm{PA}}(\mathrm{Con}(\mathrm{PA}))=\mathbf{U}.
	\]

	The nitescence operator produces
	\[
	\mathcal{N}(\mathrm{PA})
	=
	\mathrm{PA}+\mathrm{Con}(\mathrm{PA}),
	\]
	in which the same obstruction is resolved:
	\[
	V_{\mathcal{N}(\mathrm{PA})}
	(\mathrm{Con}(\mathrm{PA}))=\mathbf{T}.
	\]
	Moreover,
	\[
	\mathrm{PA}\prec_{\mathrm{rel}}\mathcal{N}(\mathrm{PA}),
	\]
    with strict increase in resolution and in the set of $\pione$ theorems. Thus the limitation generated internally by $\mathrm{PA}$ determines the direction of its canonical ascent. The ordinal comparison is subject to the condition of Theorem~\ref{thm:ordinal-test}.
\end{example}

\subsection{Horizontal enrichment and the change of structure}
\label{sec:intro-cylinder}

In the example of $\mathrm{PA}$, the extension retains every theorem of the source. It is an instance of \emph{horizontal enrichment}. A new framework may instead refute an assertion of the earlier theory, thereby excluding the conjunction of its commitments. In such a case a distinction is required between the assertion as originally formulated and the content recoverable under a different interpretation.

Consider two orthogonal projections of a right circular cylinder of radius $r$ and height $h$. Its projection along the axis is a disc of radius $r$, with circumference $2\pi r$. Its projection along a direction perpendicular to the axis is a rectangle of width $2r$ and height $h$. Within either plane, further measurements enrich the description of the corresponding figure. They leave intact the identification of the object with that figure if such an identification was assumed.

The spatial description refutes the assertion that the object itself is a plane figure. It retains the measurements by assigning them to projections of the solid. In particular, if $c$ is the measured circumference of the first outline and $w$ the width of the second, the geometry of the cylinder entails $w=c/\pi$. The relation between the two measurements follows from a structural hypothesis about their common source. The two outlines alone need not determine that source uniquely.

The discriminating condition for rupture is the refutation of an earlier commitment on the direct reading. Reinterpretation can also occur during an enrichment. Section~\ref{sec:rupture} proves that literal preservation of all decisions would exclude rupture in the present class of theories. It then defines a vertical ascent by combining rupture with strict relevance gain under a specified reading, and formalises the example of the two projections.

\section{Formal Foundations}

\subsection{Ambient Framework}
\label{sec:ambient}

We work in a sufficiently strong metatheory~$M$ (e.g.\ $\mathrm{ZFC}$ or a suitable fragment of Martin-L\"of type theory). All theories considered are first-order, consistent, and recursively axiomatizable extensions of Robinson arithmetic~$Q$. For the formalised proof operations and consistency progressions below, the base theory is elementary arithmetic $\EA=I\Delta_0+\exp$, which extends $Q$. The languages contain a common arithmetic language $\Arit$ and use a fixed countable effective signature. Arithmetical complexity and soundness refer to sentences of $\Arit$. The elementary results requiring only $Q$ are indicated separately.

\begin{definition}[Structure]
\label{def:structure}
A \emph{structure} is a tuple $S=(L_S,\, A_S,\, \mathfrak{M}_S)$ where $L_S$ is an effective first-order language containing $\Arit$, $A_S$ is a recursively enumerable set of axioms in~$L_S$ extending $\EA$ equipped with a fixed primitive recursive numeration, and $\mathfrak{M}_S$ is the class of models of~$A_S$. We write $\mathrm{Th}(S) = \{\varphi\in\mathrm{Sent}(L_S) \mid A_S\vdash\varphi\}$.
\end{definition}

\begin{notation}
We denote by $\mathbf{Str}$ the class of all structures in the sense of Definition~\ref{def:structure}. For $S\in\mathbf{Str}$ and
$\varphi\in\mathrm{Sent}(L_S)$, we write $S\vdash\varphi$ for $A_S\vdash\varphi$ and $\mathrm{Undec}(S)=\{\varphi\in\Sent(L_S)\mid S\nvdash\varphi
\text{ and }S\nvdash\neg\varphi\}$.
\end{notation}

A presentation includes the enumeration index. Proof codes carry finite computation certificates for enumerated axioms, so checking a proof uses a primitive recursive relation. The base axioms of $\EA$ are explicitly available. Standard proof operations and their elementary verifications are understood throughout~\citep{Feferman1960}. Write $\Str_{\Sigma_1}$ for those $S\in\Str$ for which every provable $\sig$ sentence holds in $\mathbb N$. A primitive recursive numeration can, for example, return the axiom enumerated at the indicated finite step, with a fixed base axiom as a default.
\subsection{Structural Valuation}
\label{sec:valuation}

A datum has no status in isolation. Before asking whether a framework settles it, one must ask whether the framework can receive it at all; and only then whether it is established, refuted, or left open. These are two distinct questions, and the valuation records both.

\begin{definition}[Structural valuation]
\label{def:valuation}
Let $S\in\mathbf{Str}$ and let $\delta$ be a \emph{datum}: an expression under the reading specified in the structure, not presumed to belong to $\mathrm{Sent}(L_S)$. The \emph{structural status} of $\delta$ relative to~$S$ is
\[
V_S(\delta)=
\begin{cases}
\mathbf{I}, & \delta\notin\mathrm{Sent}(L_S),\\[1mm]
\mathbf{T}, & \delta\in\mathrm{Sent}(L_S)\ \text{and}\ S\vdash\delta,\\[1mm]
\mathbf{F}, & \delta\in\mathrm{Sent}(L_S)\ \text{and}\ S\vdash\neg\delta,\\[1mm]
\mathbf{U}, & \delta\in\mathrm{Sent}(L_S),\ S\nvdash\delta\ \text{and}\
S\nvdash\neg\delta.
\end{cases}
\]
Under the standing consistency assumption on $\mathbf{Str}$, the cases $\mathbf{T}$ and $\mathbf{F}$ are mutually exclusive, so $V_S$ is well defined. We write $\mathrm{Undec}(S)=\{\varphi : V_S(\varphi)=\mathbf{U}\}$.
\end{definition}

\begin{remark}[What the four statuses record]
\label{rem:statuses}
$\mathbf{T}$ and $\mathbf{F}$ record provability and refutability in~$S$, not model-theoretic truth: a sentence may be true and carry status $\mathbf{U}$. $\mathbf{U}$ is not a degree between $\mathbf{T}$ and $\mathbf{F}$, and still less a probability: it says that the distinction between them cannot be drawn from inside the present structure. $\mathbf{I}$ is prior to the other three and is not a further shade of $\mathbf{U}$: the structure is not undecided about~$\delta$, it has no formula in which $\delta$ can be put.

If the consistency assumption is dropped, a fifth, pathological state arises in which $S\vdash\delta$ and $S\vdash\neg\delta$. It plays no
role below and we do not carry it as a value of~$V_S$; an inconsistent structure is excluded from $\mathbf{Str}$ rather than assigned a status.
\end{remark}

\begin{remark}[Two forms of structural insufficiency]
\label{rem:two-insufficiencies}
$\mathbf{U}$ and $\mathbf{I}$ mark limitations of different kinds, and they are removed by different means.

A datum of status $\mathbf{U}$ is already expressible and merely unresolved: the structure knows what is being asked and cannot answer.
The remedy is proof-theoretic strength.

A datum of status $\mathbf{I}$ is not yet receivable: the structure is not wrong about $\delta$, it is undersized for it. No increase in proof-theoretic strength supplies the missing vocabulary; the remedy is an enrichment of the expressive framework.

Hence two ascents, governed by different components of the relevance relation:
\[
\mathbf{U}\;\longrightarrow\;\mathbf{T}/\mathbf{F}
\qquad\text{(deductive resolution)},
\]
\[
\mathbf{I}\;\longrightarrow\;\mathbf{U}/\mathbf{T}/\mathbf{F}
\qquad\text{(expressive enrichment)}.
\]
The operator constructed in Section~\ref{sec:nitescence} performs the first and, by construction, never the second: it fixes the language. This is why the two kinds of transition must be distinguished (Remark~\ref{rem:e-role}).
\end{remark}

\begin{definition}[The static horizon $\mathbf{Th}_2$]
\label{def:categories}
$\mathbf{Th}_2$ is the category whose objects are maximally consistent extensions of $\EA$ in a fixed language and whose morphisms are inclusions. Over arithmetic languages it is the \emph{static horizon} of the framework: its objects lie outside~$\mathbf{Str}$
(Proposition~\ref{prop:horizon}), and the ascension mechanism of Section~\ref{sec:nitescence} leaves every effective stage incomplete.
\end{definition}

\begin{lemma}[Undecidability and consistent extension]
\label{lem:undecidable-extension}
Let $S$ be consistent and $V_S(\varphi)=\mathbf{U}$. Then both $S\cup\{\varphi\}$ and $S\cup\{\neg\varphi\}$ are consistent.
\end{lemma}

\begin{proof}
If $S\cup\{\varphi\}$ were inconsistent then $S\vdash\neg\varphi$ by the deduction theorem, contradicting $V_S(\varphi)=\mathbf{U}$; symmetrically for $S\cup\{\neg\varphi\}$.
\end{proof}

\begin{remark}[Formal realisation and structural scope]
\label{rem:scope-domains}
The results of this paper are proved in the category of effective formal theories fixed in Section~\ref{sec:ambient}, where $\mathrm{Sent}(L_S)$, provability and refutability have their standard meanings. That is one realisation of the structural principle, not a delimitation of where the principle could apply.

The questions the valuation encodes --- can this framework receive this datum, can it settle it, and what more relevant framework would --- are not specific to arithmetic. Applying them elsewhere requires exhibiting, for the domain in question, what plays the role of a datum, of receivability, of resolution, and of ascent. Nothing here identifies a biological, physical, or organisational system with a formal theory in the absence of such an explicit representation, and we make no claim of that kind.
\end{remark}

\subsection{The Relevance Triplet}
\label{sec:relevance}

Each structure has a profile recording what it can justify, express and settle. Three numerical coordinates summarise aspects of that profile. The distinction between a set of consequences and an ordinal assigned to it is especially important at a limit stage.

\begin{definition}[Consistency strength and ordinal calibration]
\label{def:cs}
For a presented theory $S$, put $\Cset(S)=\Th(S)\cap\pione$. Three comparisons will be kept separate.
\begin{enumerate}[label=(\roman*)]
\item Fix an elementary presentation of a well-order of ordinal notations and a reference progression over $\EA$ in the sense of \citet{Beklemishev2003}. Write
\[
  B_0=\EA,\qquad B_{\xi+1}=B_\xi+\Con(B_\xi),\qquad
  B_\lambda=\bigcup_{\xi<\lambda}B_\xi\quad(\lambda\text{ limit}).
\]
With inclusion understood deductively, the ordinal coordinate is
\[
   \mathrm{cs}(S)=\rk{S}
     :=\sup\{\,\xi:\Th(B_\xi)\subseteq\Th(S)\,\}.
\]
Only comparisons within one fixed scale are made. Where the scale is exhausted the numerical coordinate is left undefined. The progression, presentations and notation system are part of the calibration.
\item The \emph{qualitative consistency comparison} is
\[
 S\prec_{\Con}T \quad\Longleftrightarrow\quad
 T\vdash\Con(S)\ \text{ and }\ S\nvdash\Con(T).
\]
This test concerns two specified proof predicates. Its definition makes no reference to the ordinal scale.
\item \emph{Interpretability} compares theories through translations of their languages~\citep{Feferman1960,Visser1990}. A proof of interpretability must specify how the axioms are validated. A comparison of numerical ranks by itself supplies no such translation.
\end{enumerate}
\end{definition}

\begin{remark}[The choice of the $\pione$-ordinal]
\label{rem:cs-coherence}
The formula class matters in an ordinal analysis. The sentence adjoined by $\mathcal N$ is itself $\pione$. The reference progression in Definition~\ref{def:cs}(i) tests which initial segments of iterated consistency are contained in the theory. This is the reason for using that progression here. An ordinal calibrated by stronger reflection principles would answer a different question~\citep{Beklemishev2003}.

Two comparisons enter even for the same formula class. The inclusion $\Cset(S)\subsetneq\Cset(\Nit(S))$ for $S\in\Str_{\Sigma_1}$ has the explicit witness $\Con(S)$. To infer a strict increase of the ordinal from this inclusion one would have to show that the new consequences suffice to cover the next reference stage. The requirement concerns the proof predicates of the presentations involved.
\end{remark}

\begin{remark}[What the ordinal records]
\label{rem:beklemishev-check}
The reference progression adds only arithmetical $\pione$ axioms to $\EA$. Hence $\Cset(S)\subseteq\Cset(T)$ implies $\rk{S}\leq\rk{T}$ whenever both ranks are defined. A new $\pione$ theorem raises the rank only if the resulting theory reaches a higher reference stage. Closed forms for the ordinals of an iterated hierarchy are sensitive to the choice of progression, of ordinal notation system, of the precise notion of $\Pi^0_1$-ordinal, and of the range of stages considered. Section~\ref{sec:well-founded} gives an exact test for strict increase.
\end{remark}

\begin{remark}[The domain of $\mathrm{cs}$]
\label{rem:cs-partial}
Clauses (ii) and (iii) define relations between theories. Statements of the form $\mathrm{cs}(S)=\alpha$ are meaningful only under clause~(i). When the reference scale is exhausted, the qualitative comparison of the two specified consistency sentences remains available. The ordinal comparison then requires a further choice of scale.
\end{remark}

\begin{definition}[Expressive Rank]
\label{def:e}
The \emph{expressive rank} $\mathrm{er}(S)=\mathrm{e}(S)\in\omega+1$ --- so named because it measures what the framework can \emph{formulate}, not how much it can prove --- is the supremum of the levels of the arithmetical hierarchy expressible in $L_S$, as given by
\[
\mathrm{e}(S) = \sup\bigl\{n\in\mathbb{N} \bigm|
\text{every }\Sigma^0_n\text{- and }\Pi^0_n\text{-formula is expressible in }L_S\bigr\}.
\]
When~$S$ can express all arithmetic formulae, $\mathrm{e}(S)=\omega$. This holds for every structure in the present domain. If a separate syntax for quantification over sets of natural numbers is specified, the same principle admits a refinement using the analytic hierarchy,
\[
\mathrm{e}^+(S) = \omega + \sup\bigl\{n\in\mathbb{N}\bigm|
\text{every }\Sigma^1_n\text{- and }\Pi^1_n\text{-formula is
expressible in }L_S\bigr\}.
\]
This optional refinement lies outside the first-order comparisons below.
\end{definition}

\begin{definition}[Resolution Power]
\label{def:r}
Fix a G\"odel numbering $\#$ of $\mathrm{Sent}(\Arit)$ common to all the structures compared. For
$n\in\mathbb{N}$ and $N\in\mathbb{N}$ with nonzero denominator put
\[
d_n^{N}(S) \;=\;
\frac{\bigl|\{\varphi\in\Sigma^0_n\cup\Pi^0_n \;:\; \#\varphi<N,\;
S\vdash\varphi\ \text{or}\ S\vdash\neg\varphi\}\bigr|}
{\bigl|\{\varphi\in\Sigma^0_n\cup\Pi^0_n \;:\; \#\varphi<N\}\bigr|},
\qquad
d_n(S) \;=\; \limsup_{N\to\infty} d_n^{N}(S),
\]
and define the \emph{resolution power}
\[
\mathrm{r}(S) \;=\; \sum_{n=0}^{\infty} 2^{-(n+1)}\, d_n(S)
\;\in\; [0,1].
\]
\end{definition}

\begin{remark}[Properties and limitations of the resolution coordinate]
	\label{rem:r-repair}
	The use of upper natural density in Definition~\ref{def:r} has two immediate consequences.
	\begin{enumerate}[nosep,label=(\alph*)]
		\item \emph{$\mathrm{r}$ is insensitive to finite change.}
        Altering the decided/undecided status of finitely many sentences changes each $d_n^N(S)$ by a quantity tending to zero as $N$ increases, hence leaves $\mathrm{r}(S)$ unchanged. In particular, a witness to the decision of a previously undecided sentence gives no positive lower bound on the increase in $\mathrm{r}$.

		\item \emph{$\mathrm{r}$ depends on the numbering.}
		Natural density is not invariant under recursive permutations of $\#$, so $\mathrm{r}$ is canonical only relative to a fixed numbering.
	\end{enumerate}
	Accordingly, $\mathrm{r}$ is retained in this paper as a descriptive coordinate only. No argument for strict resolution below depends on it.
\end{remark}

\begin{remark}[The expressive component governs the resolution of $\mathbf{I}$]
\label{rem:e-role}
$\mathrm{e}(S)$ depends only on~$L_S$, not on~$A_S$: it asks which formula classes are \emph{expressible}, not which are decided. That is not a defect but its function. $\mathbf{I}$-valued data are exactly those outside $\mathrm{Sent}(L_S)$, so what governs their resolution is the \emph{expressive component of the relevance relation}:
\[
V_S(\delta)=\mathbf{I},
\qquad
S\prec_{\mathrm{er}}S',
\qquad
\delta\in\mathrm{Sent}(L_{S'})
\;\Longrightarrow\;
V_{S'}(\delta)\in\{\mathbf{U},\mathbf{T},\mathbf{F}\}.
\]
It is $\preceq_{\mathrm{er}}$ that does this work, and not the scalar observable $\mathrm{e}$. The two must not be conflated: $\mathrm{e}$ records the availability of arithmetical formula classes and can remain unchanged under a genuine enrichment of vocabulary. Adjoining a fresh predicate symbol~$P$ to $\mathrm{PA}$ strictly enlarges $\mathrm{Sent}(L_S)$, hence strictly increases $\preceq_{\mathrm{er}}$, while leaving $\mathrm{e}=\omega$ unchanged. A datum previously extra-structural may thus become receivable with no movement of the scalar at all.

With that distinction in place, the expressive coordinate is not inert. It is constant along the \emph{horizontal} enrichment
generated by~$\mathcal{N}$, which fixes the language by construction (Definition~\ref{def:nitescence-op}), and this is exactly why
$\mathcal{N}$ cannot resolve $\mathbf{I}$-valued data. Resolving them requires a change of language, a move the nitescence operator does not
perform and does not claim to perform. The three components thus distinguish the ways a structure can be
improved. The inclusion $\preceq_{\pione}$ compares their arithmetical $\pione$ consequences, $\preceq_{\mathrm{er}}$ governs what is not yet receivable,
and $\sqsubseteq_{\mathrm{res}}$ records what has been settled.
\end{remark}

\begin{remark}[The three coordinates and the three parameters of relevance]
\label{rem:three-parameters}
The triplet is not an arbitrary bundle. It relates three parameters of the framework to three different features of a structure. Consistency is a condition of admissibility. The ordinal $\mathrm{cs}$, where defined, measures the extent of the reference consistency progression that the structure contains. The expressive rank concerns the resources of the language, and the resolution coordinate records the distribution of decisions over the arithmetical hierarchy.
\[
 \mathrm{cs}\ \leftrightarrow\ \text{iterated consistency},\qquad
 \mathrm{er}\ \leftrightarrow\ \text{expressive reach},\qquad
 \mathrm{r}\ \leftrightarrow\ \text{density of decisions}.
\]
The third correspondence raises a further issue. The conversion of $\mathbf{U}$ into $\mathbf{T}$ or~$\mathbf{F}$ concerns the status of an individual sentence.

That passage is a \emph{relation between two structures}, indexed by the sentences whose value changes. It is not a magnitude carried by a
single structure. A global density can fail to register a local transition (Remark~\ref{rem:r-repair}(a)). In a fixed language the exact comparison of Definition~\ref{def:components} takes the form
\[
S \sqsubset_{\mathrm{res}} S' \;\stackrel{\mathrm{def}}{\iff}\;
\mathrm{Undec}(S')\subsetneq\mathrm{Undec}(S),
\]
equivalently, some sentence moves from $\mathbf{U}$ to $\mathbf{T}$ or~$\mathbf{F}$ and none moves back (Proposition~\ref{prop:info-monotone}). The strict resolution arguments below use $\sqsubset_{\mathrm{res}}$:
Corollary~\ref{cor:monotonicity} and Lemma~\ref{lem:resolution} are statements in it, and Theorem~\ref{thm:canonicity}(ii) exhibits $\mathrm{Con}(S)$ as the sentence that moves.

Two consequences follow. \emph{(a)} The ordering on decision sets is partial, and it admits infinite descending chains (Remark~\ref{rem:incl-not-wf}). Well-foundedness of the first two numerical coordinates (Theorem~\ref{thm:wf-lex}) is a separate matter. \emph{(b)} The scalar $\mathrm{r}$ of Definition~\ref{def:r} is retained as a quantitative indicator for comparisons across theories differing on a set of positive density. It is a coarse companion to $\sqsubset_{\mathrm{res}}$, not its replacement.
\end{remark}

\subsection{Relevance as a relation}
\label{sec:rel-relation}

Relevance is primitively a comparison between two structures, not a number attached to one. The order of the profiles records each inclusion separately. The numerical coordinates are observables of this relation. A numerical equality can conceal a difference in the sentences a structure receives or settles (Remarks~\ref{rem:r-repair} and~\ref{rem:e-role}).

\begin{definition}[Component orderings]
\label{def:components}
In the literal comparison each structure has the profile
\[
  \bigl(\Cset(S), E(S),D(S)\bigr),\qquad
  E(S)=\Sent(L_S),\qquad D(S)=E(S)\setminus\Und(S).
\]
Write $S\preceq_{\pione}T$, $S\preceq_{\mathrm{er}}T$ and $S\sqsubseteq_{\mathrm{res}}T$ for inclusion of the respective sets, and use strict symbols for proper inclusion. The first comparison uses the full $\pione$ fragment underlying the ordinal calibration. In a common language
\[
  S\sqsubset_{\mathrm{res}}T
   \quad\Longleftrightarrow\quad \Und(T)\subsetneq\Und(S).
\]
Thus resolution records the questions settled by a structure, irrespective of the polarity of its answers.
\end{definition}

\begin{definition}[Relevance relation]
\label{def:relevance-rel}
$T$ is \emph{at least as relevant} as~$S$, written $S\preccurlyeq_{\mathrm{rel}}T$, if all three components hold:
\[
S\preccurlyeq_{\mathrm{rel}}T
\quad\stackrel{\mathrm{def}}{\iff}\quad
S\preceq_{\pione}T \ \wedge\
S\preceq_{\mathrm{er}}T \ \wedge\
S\sqsubseteq_{\mathrm{res}}T .
\]
$T$ is \emph{more relevant} than~$S$, written $S\prec_{\mathrm{rel}}T$, if in addition at least one component is strict.
\end{definition}

\begin{proposition}[$\preccurlyeq_{\mathrm{rel}}$ on the quotient]
\label{prop:rel-order}
$\preccurlyeq_{\mathrm{rel}}$ is reflexive and transitive on $\mathbf{Str}$, and induces a partial order on the quotient by
$S\equiv_{\mathrm{rel}}T \iff S\preccurlyeq_{\mathrm{rel}}T\wedge T\preccurlyeq_{\mathrm{rel}}S$.
\end{proposition}

\begin{proof}
Reflexivity is immediate in each component. The first two comparisons are transitive by inclusion of $\pione$ consequences and of sentence sets, respectively. If no sentence settled by $S$ is lost from the decision set of $T$, and none settled by $T$ is lost from that of $U$, then $D(S)\subseteq D(T)\subseteq D(U)$. A conjunction of transitive relations is transitive.
Antisymmetry on the quotient holds by construction.
\end{proof}

\begin{remark}
The decision sets include only sentences of the relevant languages. Under $L_S\subseteq L_T$, the condition $D(S)\subseteq D(T)$ is equivalently $\Und(T)\cap\Sent(L_S)\subseteq\Und(S)$. The dependence between the component orderings in the presence of arithmetic is established in Theorem~\ref{thm:rigidity}.
\end{remark}

\begin{remark}[Why three components and not one]
\label{rem:three-components}
The inclusion of $\pione$ consequences, expressive inclusion and resolution are distinct comparisons: they concern what a structure can justify, formulate and settle. A transition that loses settled statements cannot dominate on that reading. Section~\ref{sec:rupture} distinguishes the direct comparison from the comparison used for recovery.
\end{remark}

\begin{definition}[Relevance measure as observable]
\label{def:relevance}
The \emph{relevance measure} of~$S$ is the triplet of numerical observables
\[
\dot{p}(S) = \bigl(\mathrm{cs}(S),\;\mathrm{er}(S),\;\mathrm{r}(S)\bigr),
\]
compared lexicographically. It is an \emph{indicator} of Definition~\ref{def:relevance-rel}, not a definition of it.
\end{definition}

\begin{remark}[Status of the measure relative to the relation]
\label{rem:measure-status}
The relation $\preccurlyeq_{\mathrm{rel}}$ is primary. The scalar $r$ is numbering-dependent and insensitive to finite decisions (Remark~\ref{rem:r-repair}); $\mathrm{er}$ can remain unchanged under language enrichment; and $\mathrm{cs}$ is ordinal-valued only where Definition~\ref{def:cs} specifies an ordinal. The triplet is illustrative, not a premise of the main results.
\end{remark}

\begin{proposition}[Non-well-foundedness of the scalar triplet]
	\label{prop:wf-relevance}
	The full lexicographic order on
	\[
	\mathbf{Ord}\times(\omega+1)\times[0,1]
	\]
	is not well-founded.
\end{proposition}

\begin{proof}
	The third factor is not well-founded under the relevant descending ordering: for example,
	\[
	\frac12>\frac13>\frac14>\cdots.
	\]
	Hence a descent that is stationary in its first two coordinates may continue indefinitely in the third.
\end{proof}

\begin{remark}[Scope of well-foundedness]
	\label{rem:wf-scope}
	No well-foundedness of the full relevance relation follows. The positive well-foundedness result for consistency strength and expressive rank is stated separately in Theorem~\ref{thm:wf-lex}, on the restricted domain where the proof-theoretic ordinal coordinate is defined.
\end{remark}

\section{The Nitescence Theorem}
\label{sec:nitescence}

Unless explicitly stated otherwise, all structures are assumed consistent, recursively axiomatizable extensions of~$\EA$ and, in addition, $\Sigma_1$-\emph{sound} (every provable $\Sigma^0_1$ sentence is true in~$\mathbb{N}$)---a mild soundness hypothesis, standard in the analysis of reflection principles, which Lemma~\ref{lem:soundness} shows to be preserved by the ascension mechanism itself.

\subsection{From Static Closure to Canonical Ascension}
\label{sec:closure}

A classical route to the resolution of undecidability is Lindenbaum's lemma: every consistent theory admits a maximal
consistent (complete) extension, obtained by a greedy pass through an enumeration of all sentences. Before constructing the canonical operator of this paper, we record---as a matter of theorem, not of taste---why this route must be rejected.

\begin{proposition}[Horizon Inaccessibility]
\label{prop:horizon}
Let $S\in\mathbf{Str}$ be consistent. Then no complete consistent extension of~$S$ in~$L_S$ is recursively axiomatizable. Consequently, every object of~$\mathbf{Th}_2$ over an arithmetic language lies outside~$\mathbf{Str}$, and no operator producing complete extensions restricts to an operator on~$\mathbf{Str}$.
\end{proposition}

\begin{proof}
A complete, consistent, recursively axiomatizable theory is decidable: given~$\varphi$, enumerate proofs until $\varphi$ or~$\neg\varphi$
appears. But every consistent extension of~$Q$ is undecidable, by essential undecidability~\citep{Tarski1953}. Completeness and recursive
axiomatizability are therefore jointly incompatible with consistency over~$Q$.
\end{proof}

\begin{remark}[Threefold failure of maximal completion]
\label{rem:lindenbaum-failure}
Beyond Proposition~\ref{prop:horizon}, the Lindenbaum construction suffers two further defects, which we record for contrast with the
operator built below.
\emph{(a)~Non-canonicity.} If $\varphi,\psi\in\mathrm{Undec}(S)$ are mutually exclusive ($S\vdash\neg(\varphi\wedge\psi)$), beginning with $\varphi$ or with $\psi$ gives incompatible completions. In particular, for $\psi=\neg\varphi$ the first item of the enumeration can decide the outcome. The resulting theory depends on the chosen enumeration.
\emph{(b)~Non-effectivity.} For a fixed consistent effective extension $S$ of arithmetic, the consistency of $S+\chi$ is equivalent to $S\nvdash\neg\chi$. A decision procedure for this test on arbitrary $\chi$ would decide theoremhood in $S$, contrary to essential undecidability.
\emph{(c)~Staticity.} By Proposition~\ref{prop:horizon}, the limit object exits~$\mathbf{Str}$. No further consistent extension in the same language can decide a new sentence. The operator constructed in the next subsection remains effective, depends on the presentation and leaves its value within the specified domain.
\end{remark}

\subsection{The Nitescence Operator}
\label{sec:operator}

\begin{definition}[Standard consistency sentence]
\label{def:con}
Fix once and for all the standard arithmetization of syntax in the sense of Feferman~\citep{Feferman1960}. For $S\in\mathbf{Str}$,
presented by a primitive recursive numeration of its axiom set~$A_S$, let $\mathrm{Pr}_S$ be the associated provability predicate,
satisfying the Hilbert--Bernays--L\"ob derivability conditions, and set
\[
\mathrm{Con}(S) \;:=\; \neg\,\mathrm{Pr}_S(\ulcorner 0=1 \urcorner),
\]
a $\Pi^0_1$ sentence primitive-recursively computable from the presentation of~$S$.
\end{definition}

\needspace{7\baselineskip}
\begin{remark}[Intensionality]
\label{rem:intensionality}
Canonicity is asserted relative to the standard presentation. As the analysis of numerations in \citet{Feferman1960} makes clear, the same axiom set can have different arithmetical representations. Two presentations can have the same theorems while the base theory lacks a uniform proof of their equivalence. The derivability conditions alone do not identify their consistency sentences. Nothing analogous to an enumeration of $\mathrm{Sent}(L_S)$ enters the selection of the obstruction. The enumeration index and the coding of proofs form part of the given presentation of $S$.
\end{remark}

\begin{definition}[Nitescence Operator]
\label{def:nitescence-op}
The \emph{nitescence operator}
$\mathcal{N}\colon\mathbf{Str}_{\Sigma_1}\to\mathbf{Str}_{\Sigma_1}$, where $\mathbf{Str}_{\Sigma_1}$ comprises the $\Sigma_1$-sound members of $\mathbf{Str}$, is defined by
\[
\mathcal{N}(S) \;=\; \bigl(L_S,\;
A_S\cup\{\mathrm{Con}(S)\},\;
\mathfrak{M}_{A_S\cup\{\mathrm{Con}(S)\}}\bigr),
\]
i.e.\ $\mathcal{N}(S)=S+\mathrm{Con}(S)$ with its standard presentation. The map is considered on the $\Sigma_1$-sound subdomain whenever membership of its value in $\mathbf{Str}$ is asserted (Lemma~\ref{lem:soundness}).
\end{definition}

\begin{definition}[The canonical obstruction of a structure]
\label{def:phi-S}
For $S\in\mathbf{Str}$ consistent and $\Sigma_1$-sound, write
\[
\varphi_S \;:=\; \mathrm{Con}(S).
\]
We call $\varphi_S$ the \emph{canonical obstruction} of~$S$: the sentence $S$ designates for itself, in the sense of
Remark~\ref{rem:canonical-obstruction} below, and the unique datum consumed by~$\mathcal{N}$.
\end{definition}

\begin{remark}[Why $\varphi_S$ is not a choice]
\label{rem:phi-S-canonical}
The whole difference between this framework and a completion procedure turns on this point. A Lindenbaum construction is given an enumeration and must select, at each stage at which a question remains open, one of two mutually exclusive alternatives. Once consistency has been chosen as the principle to be internalised, the presentation of~$S$ determines $\varphi_S$ through the arithmetisation of its own provability predicate. Consequently
\[
\text{internal limit}
\;\Longrightarrow\;
\text{canonical obstruction } \varphi_S
\;\Longrightarrow\;
\text{canonical ascension } S+\varphi_S ,
\]
and \emph{canonical ascension} acquires an exact sense: not an extension that happens to be stronger, but the extension whose additional content is determined by the internal obstruction of the structure it extends.
\end{remark}

\begin{remark}[The canonical obstruction]
\label{rem:canonical-obstruction}
By the derivability conditions,
$S\vdash G_S\leftrightarrow\mathrm{Con}(S)$, where $G_S$ is the standard G\"odel sentence associated with the fixed standard
provability predicate $\mathrm{Pr}_S$ of Definition~\ref{def:con}~\citep{Godel1931,Kleene1952}. Indeed, writing $\Box$ for provability in $S$, the fixed point gives $G_S\leftrightarrow\neg\Box G_S$. Inside $S$, $\Box G_S$ entails both $\Box\Box G_S$ and $\Box\neg\Box G_S$, hence $\Box\bot$. Conversely $\Box\bot$ entails $\Box G_S$. Negating gives the asserted equivalence. The equivalence is presentation-relative in the sense of Remark~\ref{rem:intensionality}. The sentence adjoined by~$\mathcal{N}$ thus represents the self-referential obstruction associated with this provability predicate.
\end{remark}

\begin{definition}[Provable extension; the category $\mathbf{Th}$]
\label{def:provable-ext}
A \emph{provable extension} $S_1\to S_2$ requires $L_{S_1}\subseteq L_{S_2}$, $\mathrm{Th}(S_1)\subseteq\mathrm{Th}(S_2)$, and an elementary translation of $S_1$-proofs into $S_2$-proofs preserving their conclusions, whose correctness is provable in $\mathrm{EA}$. In particular, $\mathrm{EA}\vdash\mathrm{Con}(S_2)\to\mathrm{Con}(S_1)$ for the chosen presentations. Codes are chosen so that a translated proof of each source theorem can be inserted as a derivation in larger proofs. The objects of $\mathbf{Th}$ are the $\Sigma_1$-sound arithmetic structures in the domain of Definition~\ref{def:nitescence-op}, each equipped with its fixed effective presentation. There is a unique arrow $S_1\to S_2$ when a provable extension exists. The identity translation and composition of translations witness identities and composites.
\end{definition}

\begin{remark}[Why deductive, not axiomatic, inclusion]
	\label{rem:deductive-morphisms}
	The relevant notion of inclusion is inclusion of \emph{theorem} sets rather than literal inclusion of axiom sets. If $T$ deductively extends $S$ and proves
	$\mathrm{Con}(S)$, then
	\[
	\mathrm{Th}(\mathcal{N}(S))\subseteq\mathrm{Th}(T),
	\]
	whether or not $\mathrm{Con}(S)$ occurs among the axioms of~$T$. This is the notion required both by the functoriality statement of Proposition~\ref{prop:endofunctor}(i) and by the universal property of Theorem~\ref{thm:canonicity}(iii).

	The presentation of $S$ fixes the consistency sentence used in $\mathcal{N}(S)$. The minimality statement compares the resulting theorem sets. The stronger arrow condition supplies the proof translation used in Proposition~\ref{prop:endofunctor}(i).
\end{remark}
\begin{lemma}[Consistent extensions and a $\Sigma_1$-sound branch]
\label{lem:extension}
Let $\varphi\in\mathrm{Undec}(S)$. Then both $S\cup\{\varphi\}$ and $S\cup\{\neg\varphi\}$ are consistent. If $S$ is $\Sigma_1$-sound, at least one of these extensions is $\Sigma_1$-sound.
\end{lemma}

\begin{proof}
Consistency follows from Lemma~\ref{lem:undecidable-extension}. Indeed,
$V_S(\varphi)=\mathbf{U}$ implies $S\nvdash\varphi$ and $S\nvdash\neg\varphi$.

If each branch proved a false $\sig$ sentence, say $\sigma$ and $\rho$ respectively, then $S$ would prove $\sigma\lor\rho$ by cases. This disjunction is equivalent over $\EA$ to a false $\sig$ sentence, contradicting the hypothesis.
\end{proof}

\begin{lemma}[Soundness Propagation]
\label{lem:soundness}
If $S$ is consistent and $\Sigma_1$-sound, then $\mathcal{N}(S)$ is consistent and $\Sigma_1$-sound.
\end{lemma}

\begin{proof}
\emph{Consistency.} $S\nvdash\mathrm{Con}(S)$ by G\"odel's Second Incompleteness Theorem, and $S\nvdash\neg\mathrm{Con}(S)$ since
$\neg\mathrm{Con}(S)$ is a false $\Sigma^0_1$ sentence ($S$ being consistent) and $S$ is $\Sigma_1$-sound. Hence $\mathrm{Con}(S)\in\mathrm{Undec}(S)$, i.e.\ $V_S(\mathrm{Con}(S))=\mathbf{U}$, and $\mathcal{N}(S)$ is consistent by Lemma~\ref{lem:extension}.

\emph{$\Sigma_1$-soundness.} Let $\sigma\in\Sigma^0_1$ with $\mathcal{N}(S)\vdash\sigma$. By the deduction theorem,
$S\vdash\mathrm{Con}(S)\to\sigma$. Since $\mathrm{Con}(S)$ is~$\Pi^0_1$, the implication is provably equivalent to the $\Sigma^0_1$ sentence $\neg\mathrm{Con}(S)\vee\sigma$, which is therefore true in~$\mathbb{N}$ by $\Sigma_1$-soundness of~$S$. As $\mathrm{Con}(S)$ is true, $\sigma$ is true.
\end{proof}

\needspace{6\baselineskip}
\begin{lemma}[Deductive and qualitative consistency growth]
\label{lem:ordinal-ascent}
Let $S\in\Str_{\Sigma_1}$ and $S'=\Nit(S)$. Then
\begin{enumerate}[nosep,label=(\alph*)]
\item $S'$ is consistent and $\Sigma_1$-sound,
\item $\Th(S)\subsetneq\Th(S')$, $\Cset(S)\subsetneq\Cset(S')$ and $\Und(S')\subsetneq\Und(S)$,
\item $S\prec_{\Con}S'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is Lemma~\ref{lem:soundness}. For (b), every proof in $S$ remains a proof in the extension. The single sentence $\Con(S)\in\pione$ witnesses all three strict inclusions. For (c), $S'\vdash\Con(S)$ by construction. If $S\vdash\Con(S')$, then $S'\vdash\Con(S')$ by inclusion, contrary to the Second Incompleteness Theorem for $S'$. This reasoning gives no strict inequality between the ordinal coordinates.
\end{proof}

\begin{theorem}[Canonicity and minimality of the consistency step]
\label{thm:canonicity}
Let $S\in\mathbf{Str}$ be consistent and $\Sigma_1$-sound. Then:
\begin{enumerate}[nosep,label=(\roman*)] \item \textup{(Internality)} $\mathcal{N}(S)\in\mathbf{Str}$: the
ascension never leaves the category of effective structures.
\item \textup{(Strict resolution)} $V_S(\mathrm{Con}(S))=\mathbf{U}$ and $V_{\mathcal{N}(S)}(\mathrm{Con}(S))=\mathbf{T}$; moreover
$\Th(S)\subsetneq\Th(\Nit(S))$, $\Und(\Nit(S))\subsetneq\Und(S)$ and $S\prec_{\Con}\Nit(S)$.
\item \textup{(Universal property)} Let
\[
\mathcal{E}(S)=\bigl\{\,T\in\mathbf{Str} \bigm|
L_T=L_S,\quad\Th(S)\subseteq\Th(T)\text{ and }T\vdash\Con(S)\,\bigr\}
\]
be the class of \emph{ascending extensions} of~$S$. Every $T\in\mathcal{E}(S)$ satisfies $S\prec_{\Con}T$, and $\mathcal{N}(S)$ is the minimum of~$\mathcal{E}(S)$: for every $T\in\mathcal{E}(S)$, $\mathrm{Th}(\mathcal{N}(S))\subseteq\mathrm{Th}(T)$. Hence $\mathcal{N}(S)$ is, up to deductive equivalence, the least element of~$\mathcal{E}(S)$ in the deductive ordering. 
\item \textup{(Effectivity)} A standard presentation of $\mathcal{N}(S)$ is primitive-recursively computable from a standard
presentation of~$S$.
\item \textup{(Enumeration-freedom)} $\mathcal{N}$ consumes no enumeration of $\mathrm{Sent}(L_S)$ and makes no choice among mutually
exclusive undecidables: the adjoined sentence is determined by the fixed rule and presentation of~$S$ \textup{(}Remark~\ref{rem:canonical-obstruction}\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $A_S\cup\{\mathrm{Con}(S)\}$ is recursively enumerable, and consistency is Lemma~\ref{lem:soundness}.

(ii) $\mathrm{Con}(S)\in\mathrm{Undec}(S)$ was established in the proof of Lemma~\ref{lem:soundness}, whence $V_S(\mathrm{Con}(S))=\mathbf{U}$. Since $\mathcal{N}(S)\vdash\mathrm{Con}(S)$ and $\mathcal{N}(S)$ is consistent, $V_{\mathcal{N}(S)}(\mathrm{Con}(S))=\mathbf{T}$. The remaining inclusions and qualitative consistency comparison are Lemma~\ref{lem:ordinal-ascent}(b)--(c).

(iii) Let $T\in\mathcal{E}(S)$. Then $T\vdash\mathrm{Con}(S)$ by definition. If $S\vdash\Con(T)$, inclusion would give $T\vdash\Con(T)$, contradicting the Second Incompleteness Theorem for $T$. Hence $S\prec_{\Con} T$. For minimality, $T$ proves every axiom of $\mathcal{N}(S)$ (the axioms $A_S$ by deductive inclusion, and $\mathrm{Con}(S)$ by hypothesis), whence $\mathrm{Th}(\mathcal{N}(S))\subseteq\mathrm{Th}(T)$. Any two least elements
of $\mathcal{E}(S)$ mutually include their theorem sets and are thus deductively equivalent.

(iv) The map from a presentation of~$S$ to the sentence $\mathrm{Con}(S)$ is primitive recursive~\citep{Feferman1960}, and adjoining one axiom to a primitive recursive numeration is primitive recursive.

(v) By construction: Definition~\ref{def:nitescence-op} mentions no enumeration, and the unique adjoined sentence is $\mathrm{Con}(S)$.
\end{proof}

Theorem~\ref{thm:canonicity}(iii) identifies the deductive minimum. Among deductive extensions of~$S$ proving $\mathrm{Con}(S)$, $\mathcal{N}(S)$ is the least. Minimality has been established only within the class $\mathcal{E}(S)$ defined by provability of $\mathrm{Con}(S)$. Whether a given extension with new $\pione$ consequences factors through $\mathcal{N}(S)$ depends on whether it proves that particular sentence. Where the Lindenbaum construction made infinitely many choices at once (Remark~\ref{rem:lindenbaum-failure}), the nitescence operator makes a single move determined by the presentation.

\begin{remark}[Two independent questions]
\label{rem:vertical-horizontal}
Theorem~\ref{thm:canonicity}(iii) specifies exactly what is minimal. Any deductive extension proving $\Con(S)$ already contains $\Nit(S)$. The word \emph{canonical} concerns how this sentence was selected. The word \emph{horizontal} concerns what happens to the theory from which it was selected. An explicitly chosen axiom and a canonically generated one can both preserve every theorem of the source. Neither fact alone entails a change of paradigm.
\end{remark}

\subsection{The Nitescence Progression}
\label{sec:progression}

The operator $\mathcal{N}$ is designed to be iterated. Its transfinite iteration is precisely a Feferman progression based on
iterated consistency~\citep{Turing1939,Feferman1962}.

\begin{definition}[Nitescence Progression]
\label{def:progression}
Fix the canonical notation system for the ordinals below $\varepsilon_0$ given by Cantor normal form, with its standard fundamental sequences. For $S\in\Str_{\Sigma_1}$ define, along this system,
\[
S_0 = S,\qquad
S_{\alpha+1} = \mathcal{N}(S_\alpha),\qquad
S_\lambda = \Bigl(L_S,\;\bigcup_{\alpha<\lambda}A_{S_\alpha},\;
\mathfrak{M}_{\bigcup_{\alpha<\lambda}A_{S_\alpha}}\Bigr)
\ \text{for limit }\lambda.
\]
Use the simultaneous fixed-point construction for progressions~\citep{Feferman1962,Beklemishev2003}. At $0$ retain the given index of $S$. At each positive index $\alpha$ enumerate the axioms of $S$ together with $\Con(S_\xi)$ for every notation $\xi<\alpha$. The fixed point supplies the indices for positive $\xi$, and the clause for $\xi=0$ uses the original presentation, so that the first added axiom is precisely $\Con(S)$. A certificate for a new axiom records the earlier notation. This gives a uniformly computably enumerable family and the displayed recursion on axiom sets. At a successor the uniform presentation and the one-axiom presentation admit proof translations in both directions verifiable in $\EA$, by splitting $\xi<\alpha+1$ into $\xi<\alpha$ and $\xi=\alpha$ in each certificate. All later consistency predicates use the chosen uniform presentations. In particular each stage, including limit stages, is a recursively axiomatizable theory in the sense of Definition~\ref{def:structure}.
\end{definition}

\begin{remark}[Notation systems and paths]
\label{rem:notations}
Below~$\varepsilon_0$, Cantor normal form provides canonical notations. The presentations are fixed by Definition~\ref{def:progression}. In more general notation systems, distinct paths through Kleene's~$\mathcal{O}$ may yield deductively distinct progressions~\citep{FefermanSpector1962}. The successor step remains canonical relative to its presentation. The choice of an effective system of notations and the common procedure for enumerating the axioms supply additional data at limit stages. All statements below concerning the union are made along the single ordering fixed above.
\end{remark}

\begin{proposition}[Persistence]
\label{prop:stages}
Let $S$ be consistent and $\Sigma_1$-sound. Then every stage $S_\alpha$ of the nitescence progression is a consistent, $\Sigma_1$-sound element of~$\mathbf{Str}$, and the inclusions $S_\alpha\to S_\beta$ \textup{(}$\alpha\leq\beta$\textup{)} are provable extensions.
\end{proposition}

\begin{proof}
By induction along the notation system. Successor stages:
Lemma~\ref{lem:soundness}. Limit stages: the axiom sets increase, so $S_\lambda$ is the union of an increasing chain of consistent
theories, hence consistent by compactness; a $\Sigma^0_1$ theorem of $S_\lambda$ uses finitely many axioms, all contained in some $S_\alpha$ with $\alpha<\lambda$, and is therefore true by the induction hypothesis. Recursive axiomatizability of every stage is the uniformity clause of Definition~\ref{def:progression}. For the proof translation at fixed $\alpha\le\beta$, choose the usual elementary ordering of Cantor normal forms with transitivity verified in $\EA$. In a certificate for $\Con(S_\xi)$ the test $\xi<\alpha$ implies $\xi<\beta$, and all proofs of base axioms retain their certificates. This yields the required elementary translation on proof codes without using transfinite induction inside $\EA$.
\end{proof}

\begin{proposition}[Persistence of Structural Status]
\label{prop:info-monotone}
Let $S$ be consistent and $\Sigma_1$-sound, and let $\varphi\in\mathrm{Sent}(L_S)$. For all $\alpha\leq\beta$:
\begin{enumerate}[nosep,label=(\roman*)]
\item if $V_{S_\alpha}(\varphi)=\mathbf{T}$ then $V_{S_\beta}(\varphi)=\mathbf{T}$;
\item if $V_{S_\alpha}(\varphi)=\mathbf{F}$ then $V_{S_\beta}(\varphi)=\mathbf{F}$;
\item consequently the only non-trivial transitions along the progression are $\mathbf{U}\to\mathbf{T}$ and $\mathbf{U}\to\mathbf{F}$, and a status once settled is settled at every later stage.
\end{enumerate}
\end{proposition}

\begin{proof}
Provability persists under extension, so
$S_\alpha\vdash\varphi$ gives $S_\beta\vdash\varphi$. Were $S_\beta\vdash\neg\varphi$ as well, $S_\beta$ would be inconsistent, contradicting Proposition~\ref{prop:stages}; hence $V_{S_\beta}(\varphi)=\mathbf{T}$, which is (i). (ii) is symmetric, and (iii) follows since $\mathbf{I}$ cannot occur --- the language is fixed along the progression --- and no stage is inconsistent.
\end{proof}

\begin{remark}[Scope of the proposition]
\label{rem:persistence-scope}
Proposition~\ref{prop:info-monotone} concerns the deductively increasing progression in a fixed language. Within that progression, the progression settles statuses and never unsettles them. Expressive ascent from $\mathbf{I}$ is a different transition, governed by a different coordinate of the relevance relation (Remark~\ref{rem:two-insufficiencies}), and is not described here: the operator $\mathcal{N}$ leaves the language untouched, so along its progression $\mathbf{I}$ is invariant. No general condition of irreversibility across changes of reading is assumed.
\end{remark}

\begin{remark}[The categorical layer is not load-bearing]
\label{rem:cat-optional}
The functoriality below uses the translation clause of Definition~\ref{def:provable-ext} essentially: theorem-set inclusion alone does not yield the $\mathrm{EA}$-formalised implication between the consistency statements of the images. A reader unwilling to build proof translations into the morphisms may delete Proposition~\ref{prop:endofunctor} entirely; the substantive results --- strict inflation at every application, failure of idempotence, and absence of any closure stage --- are Lemma~\ref{lem:ordinal-ascent} and Theorem~\ref{thm:nitescence-ascension}, and neither is categorical.
\end{remark}

\begin{proposition}[$\mathcal{N}$ as a Pointed Endofunctor;
Essential Non-Idempotence]
\label{prop:endofunctor}
With morphisms the provable extensions of Definition~\textup{\ref{def:provable-ext}}:
\begin{enumerate}[nosep,label=(\roman*)]
\item $\mathcal{N}\colon\mathbf{Th}\to\mathbf{Th}$ is a functor, and the inclusions $\eta_S\colon S\hookrightarrow\mathcal{N}(S)$ form a natural transformation $\eta\colon\mathrm{Id}\Rightarrow\mathcal{N}$: the ascension is natural.
\item For every consistent $\Sigma_1$-sound~$S$, $\mathrm{Th}(\mathcal{N}(S))\subsetneq \mathrm{Th}(\mathcal{N}(\mathcal{N}(S)))$: $\mathcal{N}$ is strictly inflationary and nowhere idempotent; in particular $\mathcal{N}$ is not a closure operator.
\item There is no natural transformation $\mathcal{N}\circ\mathcal{N}\Rightarrow\mathcal{N}$; a fortiori $(\mathcal{N},\eta)$ carries no monad structure: the levels of the hierarchy never collapse.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Fix an arrow $f:S_1\to S_2$. Its proof translation gives $\EA\vdash\Con(S_2)\to\Con(S_1)$. Given a proof of $\chi$ in $\Nit(S_1)$, first apply the formalised deduction theorem to obtain an $S_1$-proof of $\Con(S_1)\to\chi$. Translate this entire proof into $S_2$. In $\Nit(S_2)$ the added axiom and the fixed $\EA$-derivation yield $\Con(S_1)$, so modus ponens gives $\chi$. All operations on proof codes are elementary and verifiable in $\EA$. The one-axiom extension gives the arrow $\eta_S$. As $\mathbf{Th}$ has at most one arrow between each pair of objects, identities, composition and naturality follow.

(ii) $\mathcal{N}(S)$ is consistent and $\Sigma_1$-sound
(Lemma~\ref{lem:soundness}), so $\mathrm{Con}(\mathcal{N}(S))\notin\mathrm{Th}(\mathcal{N}(S))$ by the Second Incompleteness Theorem, while $\mathrm{Con}(\mathcal{N}(S))\in \mathrm{Th}(\mathcal{N}(\mathcal{N}(S)))$ by construction.

(iii) A component
$\mu_S\colon\mathcal{N}(\mathcal{N}(S))\to\mathcal{N}(S)$ would be a morphism of~$\mathbf{Th}$, i.e.\ an extension, requiring $\mathrm{Th}(\mathcal{N}(\mathcal{N}(S)))\subseteq \mathrm{Th}(\mathcal{N}(S))$---contradicting~(ii).
\end{proof}

\begin{remark}[The algebraic signature of the dynamic]
\label{rem:signature}
Unlike maximal completion, $\mathcal{N}$ remains within the effective $\Sigma_1$-sound domain and is nowhere idempotent (Proposition~\ref{prop:endofunctor}).
\end{remark}

\subsection{Formal Statement}
\label{sec:formal}

\begin{theorem}[Nitescence Theorem---Ascension Formulation]
\label{thm:nitescence-ascension}
Let $S\in\mathbf{Str}$ be consistent, $\Sigma_1$-sound, and capable of expressing elementary arithmetic. The nitescence progression
$(S_\alpha)_{\alpha<\varepsilon_0}$ of Definition~\textup{\ref{def:progression}} satisfies:
\begin{enumerate}[nosep,label=(\roman*)]
\item \textup{(Internality and persistence)} every stage $S_\alpha$ is a consistent, $\Sigma_1$-sound element of~$\mathbf{Str}$.
\item \textup{(Strict perpetual enrichment)} For all $\alpha<\beta<\varepsilon_0$,
\[
 \Th(S_\alpha)\subsetneq\Th(S_\beta),\qquad
 \Und(S_\beta)\subsetneq\Und(S_\alpha),\qquad S_\alpha\prec_{\Con} S_\beta.
\]
\item \textup{(Meta-level resolution)} for every~$\alpha$, $V_{S_\alpha}(\mathrm{Con}(S_\alpha))=\mathbf{U}$ and $V_{S_{\alpha+1}}(\mathrm{Con}(S_\alpha))=\mathbf{T}$: the canonical obstruction of each level is converted from undecided value to theorem exactly one level up;
\item \textup{(Perpetual openness)} $\mathrm{Undec}(S_\alpha)\neq\emptyset$ for every~$\alpha$; moreover the total structure $S_{<\varepsilon_0}=\bigcup_{\alpha<\varepsilon_0}S_\alpha$ is itself a consistent, $\Sigma_1$-sound, recursively axiomatizable structure, hence incomplete, and $\Th(\mathcal{N}(S_{<\varepsilon_0}))\supsetneq\Th(S_{<\varepsilon_0})$: no stage is complete, and the totality of stages is but a new base for ascension.
\end{enumerate}
\end{theorem}

\begin{proof}
Proposition~\ref{prop:stages} gives (i). For $\alpha<\beta$, the stage $\beta$ contains $S_{\alpha+1}$, so it proves $\Con(S_\alpha)$. Lemma~\ref{lem:soundness} gives (iii) and supplies the witness for both strict inclusions in (ii). The reverse consistency assertion is impossible by Theorem~\ref{thm:canonicity}(iii). For (iv), dovetail the uniform enumerations over all Cantor normal forms. Every proof in the union uses only finitely many axioms, hence occurs at a single stage. Consistency and $\Sigma_1$-soundness follow. Applying Lemma~\ref{lem:ordinal-ascent} to the resulting presentation gives the last strict inclusion.
\end{proof}

\begin{theorem}[Nitescence Theorem---Relevance Formulation]
\label{thm:nitescence-relevance}
Let $S\in\mathbf{Str}$ be consistent, $\Sigma_1$-sound, and capable of expressing elementary arithmetic. Then
\[
S \;\prec_{\mathrm{rel}}\; \mathcal{N}(S),
\qquad
V_S(\varphi_S)=\mathbf{U},
\qquad
V_{\mathcal{N}(S)}(\varphi_S)=\mathbf{T},
\]
where $\varphi_S=\mathrm{Con}(S)$ is the canonical obstruction of Definition~\ref{def:phi-S}, and $\mathcal{N}(S)=S+\varphi_S$ is least among deductive extensions of~$S$ proving $\varphi_S$. That is: every admissible structure carries a canonical obstruction, determined by its presentation, whose resolution yields a strict ascent in relevance, realised by the least deductive extension of~$S$ proving that obstruction. Minimality is asserted in that sense and not among all $\preceq_{\pione}$-ascents, which is not claimed.
\end{theorem}

\begin{proof}
$S\prec_{\pione}\mathcal{N}(S)$ is Lemma~\ref{lem:ordinal-ascent}(b); $S\preceq_{\mathrm{er}}\mathcal{N}(S)$ since $L_{\mathcal{N}(S)}=L_S$; $S\sqsubset_{\mathrm{res}}\mathcal{N}(S)$ by Lemma~\ref{lem:ordinal-ascent}(b), strictly since $\mathrm{Con}(S)$ passes from $\mathbf{U}$ to $\mathbf{T}$. The valuations are Theorem~\ref{thm:canonicity}(ii) and minimality is Theorem~\ref{thm:canonicity}(iii).
\end{proof}

\begin{remark}[Two senses of strictness]
Theorem~\ref{thm:nitescence-relevance} uses the profile inclusions. Its witness is visible in the set of $\pione$ theorems and in the set of decisions. Whether the numerical triplet registers this change is a separate question, treated in Section~\ref{sec:well-founded}.
\end{remark}
\begin{center}
\small
\begin{tabular}{lll}
\hline
\textbf{Move} & \textbf{Added content determined by} & \textbf{Status} \\
\hline
$S\to S+\varphi$ & a choice among undecidables & horizontal extension \\
$S\to S+\neg\varphi$ & a choice among undecidables & horizontal extension \\
$S\to S+\varphi_S$ & the obstruction of $S$ itself & \textbf{canonical horizontal enrichment} \\
$S_\alpha\to S_{\alpha+1}$ & the obstruction of $S_\alpha$ & \textbf{iterated horizontal enrichment} \\
\hline
\end{tabular}
\end{center}

\medskip
All four rows describe deductive enrichments. The first two allow a choice of sentence and polarity. In the last two the consistency rule and the source presentation specify the added content. The distinct issue of rupture is treated in Section~\ref{sec:rupture}.

\begin{lemma}[Horizontal Decidability]
\label{lem:horizontal}
Let $S\in\Str$ be consistent and $\varphi\in\mathrm{Undec}(S)$. Then $S+\varphi$ and $S+\neg\varphi$ are consistent, both decide $\varphi$, and both satisfy $S\prec_{\mathrm{rel}}S+\varepsilon$ for $\varepsilon\in\{\varphi,\neg\varphi\}$ --- but not in general $S\prec_{\pione}S+\varepsilon$.
\end{lemma}

\begin{proof}
Consistency is Lemma~\ref{lem:undecidable-extension}. For the relation:  
$\preceq_{\pione}$ holds since $S+\varepsilon$ deductively extends~$S$; $\preceq_{\mathrm{er}}$ holds with equality of languages; $\sqsubseteq_{\mathrm{res}}$ holds because provability persists under consistent extension, strictly since $\varphi$ is settled. That $\prec_{\pione}$ may fail is witnessed by any $\varphi$ independent of~$S$ and $\Pi^0_1$-conservative over it. For example take $\EA$ with a fresh predicate $P$ and no axioms about it, and $\varphi=P(0)$. Every model of the arithmetic base admits expansions realising either answer.
\end{proof}

\begin{corollary}[Extension Principle]
\label{cor:extension-principle}
For every consistent $S$ and every $\varphi\in\mathrm{Undec}(S)$ there is $S'$ with $S\prec_{\mathrm{rel}}S'$ and $V_{S'}(\varphi)\in\{\mathbf{T},\mathbf{F}\}$; strictly in the resolution component, not in general in consistency strength. If $S$ is $\Sigma_1$-sound, $S'$ can be taken $\Sigma_1$-sound by Lemma~\ref{lem:extension}. A prescribed choice need not preserve that property. For example $S+\neg\Con(S)$ proves a false $\sig$ sentence whenever $S\in\Str_{\Sigma_1}$.
\end{corollary}

\begin{remark}[Reach, and two senses of ``canonical'']
\label{rem:reach}
Two senses of canonicity must be held apart. The \emph{successor operator} is canonical relative to a presentation. Each step $S_\alpha\mapsto S_\alpha+\varphi_{S_\alpha}$ uses the same rule. A \emph{transfinite path} through a general system of ordinal notations can carry information beyond that rule.

Turing's completeness result for consistency progressions allows the notation to depend on a given true $\pione$ sentence. Feferman's completeness results for uniform reflection likewise require care about the choice of notations~\citep{Turing1939,Feferman1962,FefermanSpector1962}. Reaching $\varphi$ along a path selected with $\varphi$ in view is different from reaching it along a progression specified in advance.

Three cases are relevant to the comparison.
\begin{enumerate}[nosep,label=(\alph*)]
\item \emph{Resolution by the specified successor rule.} The sentence $\varphi_{S_\alpha}$ becomes a theorem at stage $\alpha+1$, along with its deductive consequences over $S_\alpha$.
\item \emph{Resolution along a suitably selected progression.} The choice of ordinal notations or of a path can depend on the target sentence. The completeness results cited above concern this additional freedom.
\item \emph{Resolution by adjunction.} Either $\varphi$ or $\neg\varphi$ may be adjoined when $\varphi\in\Und(S)$. The consistency of both extensions alone gives no preference between them.
\end{enumerate}
These descriptions distinguish the information supplied to the construction. A sentence may be reachable in more than one way.
\end{remark}

\begin{remark}[This is the theorem; $\mathcal{N}$ is its realisation]
\label{rem:principle-vs-realisation}
The framework is not identified with $\mathrm{Con}$. Its content is the relevance relation of Definition~\ref{def:relevance-rel} and the claim that undecidability marks a position from which ascent is available rather than a verdict; the ascension and relevance formulations then study the canonical proof-theoretic realisation of that claim, which is where $\mathrm{Con}$ enters. The operator $\mathcal{N}(S)=S+\mathrm{Con}(S)$ is distinguished not by being the only witness but by being dictated by~$S$ rather than chosen, and minimal among extensions proving $\mathrm{Con}(S)$ (Theorem~\ref{thm:canonicity}).

The distinction matters for reading the paper correctly. The construction $S\mapsto S+\mathrm{Con}(S)$ is classical, and we claim no priority over Turing and Feferman for it. What is offered is the principle it realises, the relation it ascends along, and the characterisation of it as the least such ascent. A reader who takes $\mathcal{N}$ for the theorem has taken the instrument for the measurement.

\end{remark}

The following result identifies a single obstruction common to all stages of the chosen progression.

\begin{theorem}[Scope of Canonical Resolution]
\label{thm:scope}
There is a true $\pione$ sentence undecided at every stage of Definition~\ref{def:progression}.
\end{theorem}

\begin{proof}
Take $\Con(S_{<\varepsilon_0})$ for the uniform enumeration of the union. By Theorem~\ref{thm:nitescence-ascension}(iv) and Lemma~\ref{lem:soundness} this sentence is true and undecidable in the union. A proof or refutation at any earlier stage would persist to the union.

When the base is arithmetically sound, there is also a general argument. The union~$U$ of the progression along a fixed effective well-order with a uniform enumeration is recursively axiomatizable and arithmetically sound, since each axiom $\Con(S_\alpha)$ is true by induction. If $U$ proved all true $\Pi^0_1$ sentences, then by soundness $\Pi^0_1$-truth would coincide on that class with $U$-provability and hence be~$\Sigma^0_1$, a contradiction.
\end{proof}

\subsection{Horizontal enrichment and vertical ascent}
\label{sec:rupture}
Consider two consistent structures $S,T$ with $L_S\subseteq L_T$. The inclusion fixes a \emph{direct reading} of the old language in the new one. It tells us what it would mean to maintain a claim about the original subject. Recovering a measurement as a statement about a projection will require a second reading.

\begin{definition}[Enrichment and rupture]
\label{def:rupture}
A \emph{horizontal enrichment} is a proper deductive inclusion $\Th(S)\subsetneq\Th(T)$ on the direct reading. A \emph{rupture} occurs if
\[
  S\vdash\theta\quad\text{and}\quad T\vdash\neg\theta
  \qquad\text{for some }\theta\in\Sent(L_S).
\]
Thus $T$ rejects $S$ as a joint account on that reading. The witness may be a single commitment. Other theorems can be common to both structures.
\end{definition}

\needspace{7\baselineskip}
\begin{lemma}[Incompatibility]
\label{lem:rupture}
Rupture is equivalent to inconsistency of $A_S\cup A_T$ in $L_T$. Mere failure of theorem inclusion is insufficient.
\end{lemma}

\begin{proof}
A witness produces a contradiction in the union. Conversely, a proof of contradiction uses a finite list of axioms of $S$. Their conjunction $\theta$ is provable in $S$, and the deduction theorem gives $T\vdash\neg\theta$. For the last claim, take $S=\EA+P(0)$ and $T=\EA$ in the same expanded language with $P$ unconstrained in $T$. Then $T$ leaves $P(0)$ open and the union is consistent.
\end{proof}

\begin{theorem}[Rigidity of literal resolution]
\label{thm:rigidity}
If $T$ leaves some sentence of $L_S$ undecided, then
\[
 D(S)\subseteq D(T) \quad\Longleftrightarrow\quad \Th(S)\subseteq\Th(T).
\]
In particular a rupture precludes literal relevance dominance, even though $D$ records only that a question was settled.
\end{theorem}

\begin{proof}
The reverse implication follows by retaining proofs of either polarity. For the forward implication, let $S\vdash\theta$. Since $T$ decides $\theta$, it remains to exclude $T\vdash\neg\theta$. Choose $\psi\in\Und(T)\cap\Sent(L_S)$. Then
\[
  S\vdash\theta\lor\psi,\qquad
  T\vdash(\theta\lor\psi)\leftrightarrow\psi
       \quad\text{if }T\vdash\neg\theta.
\]
The disjunction would be settled in $S$ and open in $T$, contradicting the inclusion of decisions. Hence $T\vdash\theta$.
\end{proof}

For the structures studied here such a $\psi$ always exists. The arithmetical consequences of $T$ form a consistent computably enumerable extension of $\EA$ and are incomplete by Proposition~\ref{prop:horizon}. Consequently, on the direct reading the relevance relation coincides with deductive inclusion whenever $L_S\subseteq L_T$. Indeed, inclusion of theorems preserves all three components, and inclusion of the decision sets already forces theorem inclusion. The components describe different features, but their inclusion tests are logically dependent in this domain.

\begin{definition}[Recovery and vertical ascent]
\label{def:vertical}
Fix a second reading $\tau$ of $L_S$ in $L_T$. For precision take an effective, arity-preserving renaming of non-arithmetical predicates into distinct predicates, fixing arithmetic, equality, functions and logical operations. Extend it compositionally to formulae. The direct reading remains fixed throughout. Define
\[
 T\!\downarrow_\tau=\{\chi\in\Sent(L_S):T\vdash\tau(\chi)\}.
\]
This deductively closed theory in $L_S$ is given the enumeration obtained by searching for the indicated proofs. Write $S\srel^\tau T$ if $S\srel (T\!\downarrow_\tau)$. A \emph{vertical ascent relative to $\tau$} is a rupture on the direct reading together with $S\srel^\tau T$.
\end{definition}

The map $\tau$ specifies the subject matter of the recovered statements. It must be given independently of the desired comparison. The restriction to predicate renamings suffices to make the distinction precise in an elementary setting. The comparison measures gains on questions expressible in the source language. The target may have additional expressive resources. The same change of reading can occur during enrichment. The discriminating test is the refutation on the direct reading.

\begin{theorem}[Criterion for vertical ascent]
\label{thm:vertical}
For the fixed readings of Definition~\ref{def:vertical}, vertical ascent is equivalent to the conjunction
\[
  A_S\cup A_T\ \text{is inconsistent},\qquad
  \Th(S)\subsetneq T\!\downarrow_\tau.
\]
In particular, $\tau$ must change every witness of rupture. A comparison in purely arithmetical language therefore admits no vertical ascent under these readings.
\end{theorem}

\begin{proof}
Renaming carries logical derivations to logical derivations, so the inverse image is deductively closed. It is consistent, computably enumerable and contains $\EA$ because $\tau$ fixes arithmetic. The first condition is Lemma~\ref{lem:rupture}. Apply Theorem~\ref{thm:rigidity} to $S$ and $T\!\downarrow_\tau$. Relevance dominance implies theorem inclusion, and equality of the theorem sets would give equality of all three components. Conversely, proper inclusion preserves the profile and settles at least one previously undecided sentence, since the larger theory is consistent. If $\tau(\theta)=\theta$ for a witness of rupture, recovery would force $T$ to prove both $\theta$ and $\neg\theta$.
\end{proof}

\needspace{14\baselineskip}
\begin{example}[Separating rejection, recovery and gain]
\label{ex:separation}
Let $S\in\Str_{\Sigma_1}$ have a unary predicate $P$ with $S\vdash P(0)$. Introduce a fresh unary predicate $R$ and let $\tau$ replace $P$ by $R$, fixing every other symbol. In the joint language set
\[
   T_0=\tau(S)+\neg P(0),\qquad T_1=T_0+\Con(S),
\]
where $\tau(S)$ denotes the renamed axioms. Both targets refute $P(0)$ and prove $R(0)$. Nevertheless,
\[
   T_0\!\downarrow_\tau=\Th(S),\qquad
   T_1\!\downarrow_\tau=\Th(\Nit(S)).
\]
Indeed, every model of $S$ can be expanded after renaming by interpreting $P$ as empty. The same applies to a model of $\Nit(S)$ since $\Con(S)$ is an arithmetical sentence fixed by $\tau$. The converse follows by taking reducts and undoing the renaming. Completeness gives the displayed equalities. Both targets inherit $\Sigma_1$-soundness. Only the second comparison is a vertical ascent, witnessed by $\Con(S)$. The first exhibits rupture and recovery without a gain on the recovered questions.
\end{example}

\needspace{14\baselineskip}
\begin{example}[The cylinder revisited]
\label{ex:cylinder}
Suppose measurements are given in integer units. Let $P(0)$ assert that the object itself is a plane circle, $A(r)$ that its radius is $r$, and $W(w)$ that the second outline has width $w$. Set $S=\EA+P(0)+A(3)$ in this language. The width is unconstrained, so $V_S(W(6))=\mathbf U$.

In the cylinder description, $R(0)$ asserts that the end view is circular and $A_e(r)$ gives the radius of that view. Fix $\tau(P)=R$, $\tau(A)=A_e$ and $\tau(W)=W$. The theory $T$ records the relation between the two orthogonal projections through a single constraint on their measurements.
\[
 T=\EA+\neg P(0)+R(0)+A_e(3)
      +\forall r\,\bigl((R(0)\land A_e(r))\to W(2r)\bigr).
\]
Here $T$ refutes $P(0)$ and recovers both old axioms under $\tau$. The geometric constraint now yields $T\vdash W(6)$, a new decision on a question already expressible in $S$. This gives vertical ascent by Theorem~\ref{thm:vertical}.

Every model of $\EA$ expands to a model of each theory. In $S$ use $P=\{0\}$, $A=\{3\}$ and arbitrary $W$. In $T$ take $P=A=\varnothing$, $R=\{0\}$, $A_e=\{3\}$ and $W=\{6\}$. Thus both theories have exactly the arithmetic consequences of $\EA$. Their numerical triplets agree wherever defined. The gain lies in the connection between the two observations.
\end{example}
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Transition & Direct reading & Result on source questions\\
\midrule
$S\longrightarrow\Nit(S)$ & Inclusion & Strict gain by identity\\
$S\longrightarrow T_0$ & Refutation & Exact recovery via $\tau$\\
$S\longrightarrow T_1$ & Refutation & Strict gain via $\tau$\\
Cylinder (Example~\ref{ex:cylinder}) & Refutation & New width constraint\\
\bottomrule
\end{tabular}
\end{center}

The cylinder example uses a recovery map and a constraint linking the two views. The incompleteness theorems supply neither. The canonical operation on arbitrary admissible presentations remains the horizontal consistency step.

\subsection{Resolution and monotonicity}

\begin{lemma}[Resolution Increase, qualitative form]
\label{lem:resolution}
Let $S_1$ and $S_2$ be consistent structures with $\Th(S_1)\subseteq\Th(S_2)$ in the same language with $S_1$ $\Sigma_1$-sound and $S_2\vdash\mathrm{Con}(S_1)$. Then $\mathrm{Undec}(S_2)\subsetneq\mathrm{Undec}(S_1)$.
\end{lemma}

\begin{proof}
The argument of Corollary~\ref{cor:monotonicity} requires only deductive inclusion. Each sentence settled in $S_1$ remains settled in $S_2$, and the sentence $\Con(S_1)$ is undecided in $S_1$ by Lemma~\ref{lem:soundness} and proved in $S_2$ by hypothesis.
\end{proof}

\begin{remark}[The inclusion order is not well-founded]
\label{rem:incl-not-wf}
Fix a language containing a computable sequence of fresh unary predicates $P_i$. Let $U_n$ be $\EA$ together with the axioms $P_i(0)$ for $i\ge n$. Then $\Th(U_{n+1})\subsetneq\Th(U_n)$ and $D(U_{n+1})\subsetneq D(U_n)$ for every $n$. Indeed $U_{n+1}$ admits expansions of arithmetic models realising either truth value of $P_n(0)$, whereas $U_n$ proves it. All these structures have the same arithmetic consequences. This is a descending chain for the relevance relation itself, compatible with the well-foundedness of the first two numerical coordinates (Theorem~\ref{thm:wf-lex}).
\end{remark}

\begin{lemma}[Relevance Increase]
\label{lem:relevance-increase}
Under the hypotheses of Lemma~\textup{\ref{lem:ordinal-ascent}}, assume further that $\xi=\rk{S}$ and $\rk{\Nit(S)}$ are defined on a common scale and that $\EA\vdash\Con(S)\to\Con(B_\xi)$. Then $\dot{p}(\mathcal{N}(S))>\dot{p}(S)$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:ordinal-test} below and the inclusion of $\EA$ in $S$,
$\mathrm{cs}(\mathcal{N}(S))>\mathrm{cs}(S)$. Since the lexicographic order compares the first coordinate first, $\dot{p}(\mathcal{N}(S))>\dot{p}(S)$ regardless of the values of $\mathrm{e}$ and~$\mathrm{r}$.
\end{proof}

\begin{lemma}[Monotonicity of $\mathrm{cs}$ under Provable Extension]
\label{lem:cs-monotone}
Let $S_1\to S_2$ be a provable extension of consistent structures in the same language. Suppose both ordinal coordinates are defined on the same scale. Then $\mathrm{cs}(S_1)>\mathrm{cs}(S_2)$ is impossible; in the lexicographic comparison of Definition~\textup{\ref{def:relevance}} we may accordingly treat $\mathrm{cs}(S_2)\geq\mathrm{cs}(S_1)$.
\end{lemma}

\begin{proof}
Every reference stage deductively contained in $S_1$ is deductively contained in $S_2$. Taking suprema proves the ordinal inequality. For the qualitative comparison a reverse strict inequality would require $S_1\vdash\mathrm{Con}(S_2)$. Since $S_2$ extends~$S_1$, this yields $S_2\vdash\mathrm{Con}(S_2)$, contradicting the Second Incompleteness Theorem. As for interpretability, the identity translation interprets $S_1$ in~$S_2$.
\end{proof}

\begin{remark}
The proof isolates where canonicity lives (Remark~\ref{rem:vertical-horizontal}). The consistency rule selects its sentence from the given presentation. In the general extension principle, the choice of $\varepsilon$ is free under the requirement of consistency alone. Both constructions preserve the source theory. A rupture requires a further comparison on the direct reading (Definition~\ref{def:rupture}).
\end{remark}

\section{Corollaries}

\begin{corollary}[Nitescent chain]
\label{cor:ascension}
For every consistent, $\Sigma_1$-sound~$S$ the chain
\[
S \;\prec_{\mathrm{rel}}\; \mathcal{N}(S)
\;\prec_{\mathrm{rel}}\; \mathcal{N}^2(S)
\;\prec_{\mathrm{rel}}\; \cdots
\]
is strictly increasing at every step, and each arrow is generated by the canonical obstruction of its source: the sentence resolved at stage $\alpha+1$ is $\varphi_{S_\alpha}$. No step involves a choice.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:nitescence-relevance} at each stage, legitimate by Proposition~\ref{prop:stages}.
\end{proof}

\begin{remark}[Canonical and freely chosen extensions]
\label{rem:chain-contrast}
For an arbitrary $\varphi\in\Und(S)$ either polarity gives a consistent enrichment by Lemma~\ref{lem:horizontal}. Only the specified positive consistency step is used in Corollary~\ref{cor:ascension}. The branch chosen by that rule remains in $\Str_{\Sigma_1}$.
\end{remark}

\begin{remark}[Strict resolution and the numerical triplet]
	\label{rem:second-step}
	Adjoining a single undecidable need not raise $\mathrm{cs}$, cannot raise $\mathrm{e}$ (the language is unchanged), and no strict increase in $\mathrm{r}$ follows merely from one sentence having been settled (Remark~\ref{rem:r-repair}(a)). Whether a particular horizontal adjunction raises consistency strength is a question about that sentence, not about the step as such.

For the example with the unconstrained predicate in Lemma~\ref{lem:horizontal}, the two adjunctions preserve every arithmetic consequence by the model expansion argument. Hence $\mathrm{r}$ and the ordinal, wherever defined, remain unchanged. Both adjunctions nevertheless settle the same previously undecided sentence.
\end{remark}

\begin{corollary}[Monotonicity of Resolution]
\label{cor:monotonicity}
Let $S_1\to S_2$ be a provable extension of consistent structures in the same language, with $S_1$ $\Sigma_1$-sound and $S_2\vdash\mathrm{Con}(S_1)$. Then $\mathrm{Undec}(S_2)\subsetneq\mathrm{Undec}(S_1)$.
\end{corollary}

\begin{proof}
If $\varphi\in\mathrm{Undec}(S_2)$, then $S_2$ neither proves nor refutes~$\varphi$; a fortiori the weaker theory~$S_1$ neither proves nor refutes it, so $\varphi\in\mathrm{Undec}(S_1)$, establishing the inclusion. For strictness: $\mathrm{Con}(S_1)\in\mathrm{Undec}(S_1)$ (Second Incompleteness Theorem together with $\Sigma_1$-soundness, as in Lemma~\ref{lem:soundness}), while $\mathrm{Con}(S_1)\notin\mathrm{Undec}(S_2)$ by hypothesis.
\end{proof}

\begin{corollary}[No Summit]
\label{cor:no-summit}
The class $\Str_{\Sigma_1}$ contains no maximal element for literal relevance or deductive inclusion. Every $S$ in this class admits $\Nit(S)$ in the same class with $S\srel\Nit(S)$ and $\Th(S)\subsetneq\Th(\Nit(S))$. Each target can itself serve as the source of a further canonical step. Together with Theorem~\textup{\ref{thm:wf-lex}}, this distinguishes two questions. The structural coordinates $(\mathrm{cs},\mathrm{er})$ are well-founded below on $\mathbf{Str}_0$, while no admissible stage is maximal under the relevance relation. Descents terminate in the first two numerical coordinates only (Remark~\ref{rem:wf-scope}).
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:nitescence-relevance} and Lemma~\ref{lem:ordinal-ascent}.
\end{proof}

\section{Ordinal Calibration and Well-Foundedness}
\label{sec:well-founded}
The stage $\alpha$ in $S_\alpha$ counts iterations from $S$. The value $\rk{S_\alpha}$ compares their deductive effect with the reference progression $B_\xi$ from $\EA$. These indices answer different questions. In this section the reference order is fixed, well founded and long enough for every rank and successor mentioned. The zero, successor and limit clauses of Definition~\ref{def:cs} hold for the chosen presentations.

\begin{theorem}[Exact criterion for an ordinal increase]
\label{thm:ordinal-test}
Let $S\in\Str_{\Sigma_1}$ have rank $\xi$, and let $T$ deductively extend $S$. Suppose the ranks under discussion are defined. Then
\[
 \rk{T}>\xi \quad\Longleftrightarrow\quad T\vdash\Con(B_\xi).
\]
In particular,
\[
 \rk{\Nit(S)}>\rk{S}
 \quad\Longleftrightarrow\quad
 S\vdash\bigl(\Con(S)\longrightarrow\Con(B_\xi)\bigr).
\]
\end{theorem}

\begin{proof}
The indices of reference stages contained in $S$ form an initial segment. The stage at its supremum $\xi$ is contained in $S$. The zero case uses the base, a successor supremum must be attained, and at a limit every proof uses finitely many earlier axioms. Hence $T$ contains $B_\xi$. Its rank exceeds $\xi$ precisely when it contains $B_{\xi+1}=B_\xi+\Con(B_\xi)$. Apply the deduction theorem to $T=\Nit(S)$ for the last assertion.
\end{proof}

\begin{corollary}[A sufficient formalised reduction]
\label{cor:calibration}
With the hypotheses above, suppose that $\EA$ proves that every $B_\xi$-proof of $0=1$ yields an $S$-proof of $0=1$. Then
\[
  \mathrm{cs}(\Nit(S))>\mathrm{cs}(S),\qquad
  \dot p(\Nit(S))>_{\rm lex}\dot p(S).
\]
In particular, it suffices to have \emph{$\EA$-provable $\pione$-regularity} at $\xi$ in the sense of \citet[Section~2]{Beklemishev2003}, i.e.\ an $\EA$-proof of $\pione$-equivalence between $S$ and $B_\xi$.
\end{corollary}

\begin{proof}
Contraposition gives $\EA\vdash\Con(S)\to\Con(B_\xi)$, hence the required implication in $S$. Formalised $\pione$-equivalence supplies the proof implication at the contradiction, regarded as a $\pione$ sentence. The first coordinate then decides the lexicographic comparison.
\end{proof}

\begin{example}[A calibrated step]
For $S=B_\xi$ with the reference presentation, the identity on proofs supplies the reduction. Each stage is sound by transfinite induction from $\EA$ in the standard model. The Second Incompleteness Theorem excludes $B_{\xi+1}$ from $B_\xi$ and $B_{\xi+2}$ from $B_{\xi+1}$. Thus $\rk{S}=\xi$ and $\rk{\Nit(S)}=\xi+1$.
\end{example}

\begin{remark}[The first limit]
\label{rem:limit-test}
Take $B=B_\omega=\bigcup_{n<\omega}B_n$. Suppose $\Th(S)=\Th(B)$ for the presentation under consideration. Then $\rk{S}=\omega$ by the Second Incompleteness Theorem for $B$. The precise question is whether $S+\Con(S)$ proves $\Con(B)$. For every fixed $n$, $S$ already proves $\Con(B_n)$. A list of these external facts gives no uniform proof conversion at the limit. If $\Nit(S)\nvdash\Con(B)$, both ranks are $\omega$ although $\Con(S)$ is a new $\pione$ theorem.
\end{remark}

\begin{remark}[Iteration]
For strict growth throughout a progression, it suffices to verify the reduction at each source stage, including limit stages, on a common scale. For $\alpha<\beta$, strictness at $\alpha+1$ and monotonicity from $\alpha+1$ to $\beta$ then give strictness for the pair. Theorem~\ref{thm:nitescence-ascension} needs none of these additional ordinal hypotheses.
\end{remark}

\begin{theorem}[Well-Foundedness of Consistency Strength, restricted]
\label{thm:wf-cs}
Let $\mathbf{Str}_0\subseteq\mathbf{Str}$ be the class of structures for which the rank of Definition~\ref{def:cs}(i) is defined, ordered by their $\Pi^0_1$-ordinal values. Then the strict comparison of these values is well-founded.
\end{theorem}

\begin{proof}
Immediate from the well-foundedness of the ordinals.
\end{proof}

\begin{remark}[What is not claimed]
\label{rem:wf-cs-scope}
The result concerns descending sequences of ordinal values. It makes no assertion about the qualitative consistency comparison or interpretability. For the full relevance relation Remark~\ref{rem:incl-not-wf} exhibits a descending chain.
\end{remark}

\begin{theorem}[Well-Foundedness of the Structural Coordinates]
\label{thm:wf-lex}
The ordering $(\mathbf{Str}_0,\,\leq_{(\mathrm{cs},\mathrm{er})})$ is well-founded: there is no infinite sequence $S_0,S_1,S_2,\dots$ with $(\mathrm{cs},\mathrm{er})(S_{n+1})<_{\rm lex}(\mathrm{cs},\mathrm{er})(S_n)$ for all~$n$, with all $S_n\in\mathbf{Str}_0$. No conclusion about well-foundedness of the full realised relevance ordering follows from these two coordinates alone.
\end{theorem}

\begin{proof}
The lexicographic product of well-founded orders is well-founded~\citep{Simpson2009}; by Theorem~\ref{thm:wf-cs}, $\leq_{\mathrm{cs}}$ is well-founded \emph{on $\mathbf{Str}_0$}, and $\omega+1$ is well-ordered.
Proposition~\ref{prop:wf-relevance} shows only that the ambient scalar product is not well-founded; it does not exhibit a descending chain of realised structural measures.
\end{proof}

\begin{remark}[Grounded yet open]
The first two numerical coordinates are well-founded on $\mathbf{Str}_0$, while the canonical progression has no last stage under deductive inclusion (Corollary~\ref{cor:no-summit}). The two conclusions concern different orders.
\end{remark}

\section{Illustrative Applications}
\label{sec:applications}

\begin{remark}[Status of this section]
\label{rem:applications-status}
The cases below are offered as an \emph{interpretive thesis}, not as evidence. The claim is that Nitescence models one recurrent mechanism of mathematical development --- local obstruction followed by structural enlargement --- and that the model fits these episodes. The claim is not that mathematics is shown to evolve this way, still less that the relevance measure of a historical framework can be computed.
\end{remark}

\subsection{The Continuum Hypothesis}

Assuming the consistency of $\mathrm{ZFC}$, the Continuum Hypothesis~(CH) is independent of it~\citep{Godel1940,Cohen1963}. In the language of set theory, $V_{\mathrm{ZFC}}(\mathrm{CH})=\mathbf{U}$. Both $\mathrm{ZFC}+\mathrm{CH}$ and $\mathrm{ZFC}+\neg\mathrm{CH}$ are horizontal enrichments of their common source. They are incompatible with each other. Incompatibility by itself gives no reason to rank one branch above the other. The example uses only the deductive comparison and the valuation, which make sense in set theory independently of the arithmetic scale.

The two branches exhibit an exact symmetry of resolution for this particular datum,
\[
 V_{\mathrm{ZFC}+\mathrm{CH}}(\mathrm{CH})=\mathbf T,\qquad
 V_{\mathrm{ZFC}+\neg\mathrm{CH}}(\mathrm{CH})=\mathbf F .
\]
The two extensions are equiconsistent with the common base. The language is unchanged. Deductive inclusion holds from the base to either branch, whereas each branch refutes an axiom of the other. The latter comparison establishes a rupture in the sense of Definition~\ref{def:rupture}. A vertical ascent would additionally require a strict gain in relevance under a specified recovery of the earlier questions.

Large cardinal axioms provide another instance of the distinction between strength and the resolution of specified statements~\citep{Kanamori2003}. Under suitable large cardinal hypotheses the Martin--Steel theorem establishes projective determinacy~\citep{MartinSteel1989}. Such a gain in mathematical content can be stated precisely without assigning a numerical density to the newly decided sentences. The example uses no ordinal assignment to theories of sets.

\subsection{Fermat's Last Theorem}

Fermat's Last Theorem (FLT) illustrates an important distinction between an unproved statement and an undecidable one. Undecidability is a relation between a sentence and a fixed formal system, established by proof; no such result was obtained for FLT. Its historical status as an open problem therefore provides no instance of structural ascension in the sense defined here.

A second distinction concerns the framework in which a theorem is proved and the minimal framework sufficient for its proof. Wiles' argument~\citep{Wiles1995} is presented in a setting that prima facie invokes Grothendieck universes, but the ambient setting of a proof need not coincide with the minimal frame for its conclusion. McLarty has shown that the Grothendieck apparatus used in the relevant cohomological arguments can be developed in finite-order arithmetic~\citep{McLarty2010,McLarty2020}. The minimal formal framework sufficient for FLT is not determined here.

Thus FLT is not presented as an application of the Nitescence Theorem, but as an illustration of a methodological distinction: the framework in which a theorem is first proved and the minimal framework in which it is provable are different objects. Locating the latter is generally a separate proof-theoretic problem and cannot be inferred merely by inspecting the former.

\section{The Relative Operator}
\label{sec:relative}

$\mathcal{N}$ answers a question posed by a structure: \emph{what does my own limit require of me?} It says nothing about a question posed by a statement: \emph{what structure is needed to realise this?} The two are not interderivable, and the second has no operator in the
framework as developed so far. This section supplies one, together with the measurement it depends on, and delimits where it is informative.

\subsection{Virtual hypothesis and admissible family}

\begin{definition}[Virtual extension]
\label{def:virtual}
For $S\in\mathbf{Str}$ and $\varphi\in\mathrm{Sent}(L_S)$, the \emph{virtual extension} is $S^\varphi := S+\varphi$, used not as a candidate frame but as a \emph{probe}: it is the theory in which $\varphi$ is posited, and the object of interest is how far it exceeds $S$, not that it proves $\varphi$. The probe may be inconsistent, in which case it lies outside $\Str$ and no consistent stage absorbs even its first arithmetical fragment.
\end{definition}

\begin{definition}[Admissible family]
\label{def:admissible}
An \emph{admissible family} over $S$ is a class $\mathfrak{F}=(S_\alpha)_{\alpha\in\mathrm{OT}}$ of structures in the same language indexed by a fixed well-order with least element $0$, defined from $S$ alone and \emph{not mentioning}~$\varphi$, with $S_0=S$ up to deductive equivalence, each $S_\alpha$ a deductive extension of~$S$, and the family increasing by deductive inclusion, hence also in $\preccurlyeq_{\mathrm{rel}}$. The canonical example is the Turing--Feferman progression $S_\alpha=\mathcal{N}^\alpha(S)$ of Definition~\ref{def:progression}; iterated uniform reflection and extension by transfinite induction $S+\mathrm{TI}(\alpha)$ give further examples whenever they satisfy these requirements.
\end{definition}

\begin{remark}[Why the family must exclude $\varphi$]
\label{rem:family-exclusion}
Without that restriction one could, whenever $S+\varphi$ is consistent, simply place it at the first successor. It proves $\varphi$ and is minimal among extensions doing so. Requiring $\mathfrak{F}$ to be specified before $\varphi$ is what makes the question ``which structural principles
suffice?'' different from ``assume it''. The family is a \emph{parameter} of everything below, and we write $\mathcal{R}^{\mathfrak{F}}$ where it matters: different families give different operators, and no claim of family-independence is made.
\end{remark}

\subsection{The relative spectrum}

Measurement of $S^\varphi$ over $S$ is not a single ordinal. The appropriate instrument exists in the literature: Beklemishev's \emph{conservativity spectra}~\citep{Beklemishev2017}, which characterise the strength of a theory level by level in the arithmetic hierarchy by means of iterated reflection. The family-relative construction below takes its motivation from these spectra. Its coordinates use the first stage of a prescribed family that covers the relevant fragment. They need not equal ordinals obtained from a reference reflection progression.

\begin{definition}[Relative spectrum]
\label{def:spectrum}
Fix an admissible family $\mathfrak{F}$ and an indexing convention. For any deductive extension $T$ of $S$ and any $n\geq 1$, let $\alpha_n(T/S)$ be the least $\alpha$ such that the $\Pi^0_n$-consequences of $T$ are contained in those of $S_\alpha$, when such an $\alpha$ exists. The \emph{relative spectrum of $T$ over~$S$} is
\[
\Sigma_S(T) \;=\; \bigl(\alpha_1(T/S),\,\alpha_2(T/S),\,\dots\bigr).
\]
For a sentence $\varphi\in\mathrm{Sent}(L_S)$, its \emph{relative spectrum over~$S$} is that of its virtual extension:
\[
\Sigma_S(\varphi) \;:=\; \Sigma_S(S^\varphi) \;=\; \Sigma_S(S+\varphi).
\]
$\alpha_n(T/S)=0$ says that $T$ adds no $\Pi^0_n$ strength to~$S$; in particular $\Sigma_S(S)=\bar{0}$. Hierarchy classes are taken up to provable equivalence over $\EA$, with vacuous quantifiers allowed. Individual coordinates can be discussed even when the full spectrum is undefined.
\end{definition}

\begin{remark}[Not a numerical degree]
\label{rem:not-a-degree}
The spectrum is a sequence of ordinals indexed by complexity level, not a real number. The intuition of a graded or ``spectral'' relevance
is thereby given a rigorous form, and the temptation to a percentage is removed: there is no single scalar of relevance, because a hypothesis can add much at one level and nothing at another. Existence of the coordinates is not automatic and is part of the hypothesis of every comparison involving them. Each stage $S_\alpha$ has a full spectrum since it covers its own consequences.
\end{remark}

\subsection{The operator, and where it is defined}

\begin{definition}[Proof threshold]
\label{def:Rprov}
When the set is non-empty,
\[
\mathcal{R}^{\mathrm{prov}}_S(\varphi) \;=\; S_{\alpha_{\mathrm{prov}}},
\qquad
\alpha_{\mathrm{prov}} = \min\{\alpha : S_\alpha \vdash \varphi\}.
\]
This asks: which is the first frame of the family that \emph{proves} $\varphi$?
\end{definition}

\begin{definition}[Spectral realisation]
\label{def:Rspec}
When all coordinates of the probe exist and the set is non-empty,
\[
\mathcal{R}^{\mathrm{spec}}_S(\varphi) \;=\; S_{\alpha_{\mathrm{spec}}},
\qquad
\alpha_{\mathrm{spec}} = \min\{\alpha :
\Sigma_S(\varphi)\preceq\Sigma_S(S_\alpha)\},
\]
with $\preceq$ coordinatewise. This asks: which is the first frame that \emph{absorbs the whole structural force} the hypothesis introduces?
\end{definition}

\begin{remark}[Two operators, not one]
\label{rem:two-operators}
The definitions ask distinct questions. The first concerns provability of a single sentence. The second concerns all consequences of the virtual extension at every level of the arithmetic hierarchy. In a deductively increasing family there is a close relation between these tests. A stage proving $\varphi$ already contains the consequences of $S+\varphi$. For arithmetic sentences the converse follows at the complexity level at which the sentence itself occurs.
\end{remark}

\begin{proposition}[Coincidence of the two thresholds]
\label{prop:prov-le-spec}
For an arithmetic sentence $\varphi$, the two operators have the same domain and
\[
  \alpha_{\mathrm{prov}}=\alpha_{\mathrm{spec}}
\]
whenever defined. If $\varphi\in\Pi^0_n$, then $\alpha_m(S^\varphi/S)=\alpha_{\mathrm{prov}}$ for every $m\geq n$ on that domain.
\end{proposition}

\begin{proof}
Suppose $S_\beta\vdash\varphi$. As $S_\beta$ extends $S$, it proves every consequence of $S+\varphi$. Hence every coordinate of the probe exists and is at most the corresponding coordinate of $S_\beta$. The first stage covering the latter fragment also covers the former. This gives $\alpha_{\mathrm{spec}}\leq\alpha_{\mathrm{prov}}$.

Conversely choose $n$ such that $\varphi\in\Pi^0_n$. If $\beta$ qualifies for spectral realisation then
\[
  \alpha_n(S^\varphi/S)\leq\alpha_n(S_\beta/S)\leq\beta.
\]
At the first of these indices the stage already proves $\varphi$, since $\varphi$ itself occurs in the fragment. By nesting, $S_\beta$ proves it too. The same argument applies to every $m\ge n$, and the first part gives the matching upper bound.
\end{proof}

\begin{remark}[The domain is a hypothesis, not a detail]
\label{rem:R-domain}
Both minima exist once the defining sets are non-empty. Theorem~\ref{thm:scope} gives an explicit example for which neither exists in the fixed consistency progression. The agreement of thresholds still leaves room for differences at lower complexity levels.
\end{remark}

\begin{theorem}[Duality]
\label{thm:duality}
Let $S\in\Str_{\Sigma_1}$. $\mathcal{N}$ takes a structure to the frame demanded by the obstruction that structure generates, $\varphi_S$ being a function of~$S$; $\mathcal{R}$ takes a statement to the least frame of $\mathfrak{F}$ realising it, the datum being a function of~$\varphi$. Both land in structures ordered by $\preccurlyeq_{\mathrm{rel}}$, and for $\mathfrak{F}$ the consistency progression the two agree up to deductive equivalence at the canonical obstruction, giving
\[
\mathcal{N}(S)
\;=\;\mathcal{R}^{\mathrm{prov}}_S(\varphi_S)
\;=\;\mathcal{R}^{\mathrm{spec}}_S(\varphi_S).
\]
\end{theorem}

\begin{proof}
For $\varphi_S=\mathrm{Con}(S)$ the virtual extension is $S^{\varphi_S}=S+\mathrm{Con}(S)=\mathcal{N}(S)$, deductively equivalent to $S_1$. Thus the probe and the first stage are the \emph{same deductive theory}, not merely two theories proving the same sentence. Hence $\Sigma_S(\varphi_S)=\Sigma_S(S_1)$ coordinatewise, so $\alpha_{\mathrm{spec}}\leq 1$; and $S_1\vdash\varphi_S$, so $\alpha_{\mathrm{prov}}\leq 1$.

Stage $0$ fails for both. $S_0=S$ has $\Sigma_S(S_0)=\bar{0}$, whereas $\mathrm{Con}(S)$ is a $\Pi^0_1$ consequence of $S^{\varphi_S}$ not provable in $S$ by the Second Incompleteness Theorem, so the $\Pi^0_1$ coordinate of $\Sigma_S(\varphi_S)$ is non-zero and absorption fails;
the same instance of $\mathrm{G2}$ gives $S_0\nvdash\varphi_S$. Hence both minima equal~$1$.
\end{proof}

\begin{remark}[What the duality proof required]
\label{rem:duality-care}
The identity $S^{\varphi_S}=\mathcal{N}(S)$ identifies the first stage with the probe up to deductive equivalence. The coincidence of the two thresholds for arithmetic sentences has a more general reason. Proposition~\ref{prop:prov-le-spec} uses inclusion of consequences in the forward direction and the occurrence of the sentence in one of the tested fragments in the reverse direction.
\end{remark}

\begin{corollary}[An internal scale]
\label{cor:internal-scale}
In the fixed progression based at $S$, the spectrum of each stage's consistency sentence satisfies
\[
  \Sigma_S\bigl(\Con(S_\alpha)\bigr)=(\alpha+1,\alpha+1,\ldots)
     \qquad(\alpha<\varepsilon_0).
\]
\end{corollary}

\begin{proof}
The first stage proving $\Con(S_\alpha)$ is $\alpha+1$ by Theorem~\ref{thm:nitescence-ascension}(iii) and persistence. Since this sentence is $\pione$, Proposition~\ref{prop:prov-le-spec} identifies every coordinate with that threshold.
\end{proof}

This exact successor value is relative to the family based at $S$. It requires no strict increase on the external scale based at $\EA$.

\subsection{The critical coordinate, and what it costs}

\begin{theorem}[Critical coordinate]
\label{thm:critical}
Let $\varphi\in\Pi^0_n$ and suppose $\alpha_n(S^\varphi/S)$ exists. Then
\[
\alpha_n(S^\varphi/S)=0
\quad\Longleftrightarrow\quad
S\vdash\varphi .
\]
\end{theorem}

\begin{proof}
If $\alpha_n=0$ then $S^\varphi$ is $\Pi^0_n$-conservative over $S$; since $S^\varphi\vdash\varphi$ and $\varphi\in\Pi^0_n$, we get $S\vdash\varphi$. Conversely if $S\vdash\varphi$ then $S^\varphi$ and $S$ have the same theorems, so every coordinate vanishes.
\end{proof}

\begin{corollary}[No shortcut]
\label{cor:no-shortcut}
On this domain, testing whether the $n$-th coordinate is zero is equivalent to deciding whether $S\vdash\varphi$. The full value of the coordinate can carry further information about the stage of proof.
\end{corollary}

\begin{remark}[Where the information actually is]
\label{rem:above-n}
By Proposition~\ref{prop:prov-le-spec}, the spectrum is constant from the critical coordinate onwards. The potentially new information lies in the lower coordinates. Neither their effective accessibility nor their non-triviality is guaranteed.
\end{remark}

\begin{definition}[Structural footprint]
\label{def:footprint}
Let $\varphi\in\Pi^0_n$ with a specified complexity level $n$ and a defined spectrum. The \emph{structural footprint} of $\varphi$ over $S$ is the whole spectrum with its critical coordinate removed:
\[
\mathrm{Foot}_S(\varphi)
\;=\;
\bigl(\underbrace{\alpha_1,\dots,\alpha_{n-1}}_{\text{shadow}};\;
\underbrace{\alpha_{n+1},\alpha_{n+2},\dots}_{\text{extension}}\bigr).
\]
The coordinates below~$n$ form the \emph{shadow}: the simpler consequences the hypothesis imposes. Those above form the \emph{extension}: the more complex consequences it generates. The coordinate $\alpha_n$ itself is excluded, being by Theorem~\ref{thm:critical} a mirror of the original question. Each coordinate of the extension equals the proof threshold by Proposition~\ref{prop:prov-le-spec}.
\end{definition}

\begin{remark}[The shadow is not the poor relation]
\label{rem:shadow} The upper spectrum requires a stage proving $\varphi$, since $\varphi$ belongs to the corresponding consequence class. Lower coordinates need not require this, although their effective accessibility is not guaranteed (Proposition~\ref{prop:sigma1-collapse}).
\end{remark}

\begin{example}[A vanishing first coordinate]
\label{ex:zero-shadow}
Take $S\in\Str_{\Sigma_1}$ and $\varphi=\neg\Con(S)$, written at level $\Pi^0_2$ by a vacuous universal quantifier. The probe is consistent by Lemmas~\ref{lem:undecidable-extension} and~\ref{lem:soundness}. Its first coordinate is zero in every admissible family, even though no $\Sigma_1$-sound stage proves $\varphi$.

Indeed, suppose $S+\neg\Con(S)\vdash\pi$ for $\pi\in\pione$. Then $S+\neg\pi\vdash\Con(S)$. In $S+\neg\pi$, formalised $\Sigma_1$-completeness gives $\mathrm{Pr}_S(\ulcorner\neg\pi\urcorner)$. Any proof of a contradiction from $S+\neg\pi$ would supply an $S$-proof of $\pi$ by the formalised deduction theorem, and hence an $S$-proof of a contradiction. Thus $S+\neg\pi$ proves its own consistency, so it is inconsistent by the Second Incompleteness Theorem. Therefore $S\vdash\pi$. This proves $\pione$-conservativity of the probe, while $\varphi$ is a false $\sig$ sentence. In the two-stage family $S,S+\neg\Con(S)$, specified by this rule, its spectrum is therefore $(0,1,1,\ldots)$.
\end{example}

\subsection{A case where the shadow collapses}

The shadow can differ from the critical coordinate, as Example~\ref{ex:zero-shadow} shows.
It does not follow that it is easier to reach, and in one recurrent situation it is exactly as hard.

\begin{proposition}[$\Sigma_1$-collapse of a $\Pi^0_1$ witness]
\label{prop:sigma1-collapse}
Let $S$ be $\Sigma_1$-complete and $\Sigma_1$-sound, let $\varphi\in\Pi^0_2$, and let $\psi\in\Pi^0_1$ be a witness of the shadow, i.e.\ $S+\varphi\vdash\psi$. Then:
\begin{enumerate}[nosep,label=(\roman*)]
\item $S\vdash\neg\psi \iff \psi$ is false;
\item consequently $S\nvdash\neg\psi \iff \psi$ is true, so establishing non-refutability of the witness is establishing the witness;
\item $\alpha_1=0$ implies $S\vdash\psi$, hence $\psi$.
\end{enumerate}
The non-refutability route is therefore equivalent to the truth of $\psi$, while the conservativity route entails its provability in~$S$, which is stronger. Neither provides an independent shortcut to the truth of~$\psi$.
\end{proposition}

\begin{proof}
(i) If $\psi$ is false then $\neg\psi$ is a true $\Sigma^0_1$ sentence, hence provable by $\Sigma_1$-completeness; conversely $S\vdash\neg\psi$ gives $\neg\psi$ true by $\Sigma_1$-soundness. 
(ii) is the contrapositive. (iii) If $\alpha_1=0$ then $\Pi^0_1(S+\varphi)\subseteq\Pi^0_1(S)$, and $\psi$ lies in the former. If $\psi$ were false, $\Sigma_1$-completeness would imply $S\vdash\neg\psi$, contradicting consistency.
\end{proof}

\begin{corollary}[Degeneracy under a false witness]
\label{cor:degenerate}
Under the hypotheses of Proposition~\ref{prop:sigma1-collapse}: if
$\psi$ is false then $S\vdash\neg\psi$ while $S+\varphi\vdash\psi$, so $S^\varphi$ is inconsistent and no coordinate of $\Sigma_S(\varphi)$ exists, since the probe proves $0=1$. The spectral analysis of $\varphi$ therefore presupposes the truth of every $\Pi^0_1$ witness of its shadow.
\end{corollary}

\begin{remark}[Scope of the collapse, and what it does not show]
\label{rem:collapse-scope}
Proposition~\ref{prop:sigma1-collapse} is conditional and its hypotheses are doing the work: $\Sigma_1$-completeness and $\Sigma_1$-soundness of~$S$, and a witness of complexity $\Pi^0_1$. These hypotheses hold for the standard arithmetical theories considered
here and are what produce the collapse in that setting.

We draw no general conclusion from it, and in particular we do \emph{not} conclude that the shadow is uninformative as such. That would be an induction from one setting. What the proposition identifies is a named property --- $\Sigma_1$-completeness --- under which a $\Pi^0_1$ shadow witness cannot separate the metatheoretic question from the arithmetical one, because falsity of a $\Pi^0_1$ witness has a finite certificate, so its negation is a true $\Sigma^0_1$ sentence and is therefore captured by $\Sigma_1$-completeness.

The collapse is caused by the arithmetic properties of the ambient theory. Every extension of $\EA$ considered here is $\Sigma_1$-complete. Within that domain the distinction between the analysis of a particular witness and the conservativity of the entire probe remains relevant. Outside that domain, a setting in which falsity has no such finite certificate would require a separate analysis.
\end{remark}

\begin{remark}[Undecidability is not a single condition]
\label{rem:footprint}
Two sentences with status $\mathbf{U}$ may nevertheless have different structural footprints (Definition~\ref{def:footprint}). For example take $S=\EA$ in a language with a fresh predicate $P$ and no extra axioms, and the admissible family $S,\Nit(S),\Nit^2(S)$. The arithmetic sentences $\Con(S)$ and $\Con(\Nit(S))$ are both undecided at $S$ by persistence and Lemma~\ref{lem:soundness}. Their footprints at level $1$ are constant with values $1$ and $2$ respectively by Proposition~\ref{prop:prov-le-spec}.
\end{remark}

\begin{openproblem}
For which effective families of sound theories can the lower coordinates of a true $\Pi^0_n$ hypothesis be determined before its proof threshold is known? Of particular interest are examples with a nonzero lower coordinate strictly below the threshold and a natural choice of the reference family.
\end{openproblem}

\section{Structural Necessity}
\label{sec:necessity}

The relevance relation compares structures by what they can settle. It says nothing about whether some principles are unavoidable in any structure whatever. That question is separate, and this section formalises it. The result is narrower than the informal argument it formalises, and we mark the gap precisely.

\subsection{The retorsion schema}

\begin{definition}[Assertion space]
\label{def:assertion-space}
An \emph{assertion space} is a triple $(\mathcal{A},W,\models)$ where $\mathcal{A}$ is a set of assertions, $W$ a set of admissible states, and ${\models}\subseteq W\times\mathcal{A}$ a support relation. The \emph{contrastive content} of $A\in\mathcal{A}$ is
\[
\mathrm{Cont}(A) \;=\; \{\, w\in W \;:\; w\not\models A \,\},
\]
the set of states the assertion rules out.
\end{definition}

\begin{definition}[Trivialism]
\label{def:trivialism}
$\mathrm{TRIV}$ is the claim that $w\models A$ for every $w\in W$ and every $A\in\mathcal{A}$: no state is ruled out by anything.
\end{definition}

\begin{axiom}[Determinacy Requirement]
\label{ax:determinacy}
An assertion is determinate only if its contrastive content is non-empty: to assert is to exclude.
\end{axiom}

\begin{theorem}[Retorsion]
\label{thm:retorsion}
Under Axiom~\ref{ax:determinacy}, the existence of a determinate assertion entails $\neg\mathrm{TRIV}$. In particular, if an assertion expressing $\mathrm{TRIV}$ is determinate, its content is false.
\end{theorem}

\begin{proof}
Let $A\in\mathcal A$ be determinate. By Axiom~\ref{ax:determinacy} some $w\in W$ fails to support $A$. This pair $(w,A)$ witnesses $\neg\mathrm{TRIV}$, including when $A$ itself asserts trivialism.
\end{proof}

\begin{remark}[Where the weight of the argument lies]
\label{rem:retorsion-honest}
Axiom~\ref{ax:determinacy} already excludes trivialism whenever a determinate assertion exists. The point of retorsion is to expose this presupposition, not to derive non-triviality from weaker premises. A rejection of the axiom is itself determinate only insofar as it excludes an alternative. The conclusion remains conditional on the axiom.
\end{remark}

\begin{corollary}[Non-triviality and consistency]
\label{cor:nt-con}
For a theory $S$, put
\[
\mathrm{NT}(S) \;:\iff\; \exists\varphi\in\mathrm{Sent}(L_S)\;
(S\nvdash\varphi).
\]
If the logic of $L_S$ validates explosion and $S$ extends elementary arithmetic, then $\mathrm{NT}(S)$ is equivalent in the metatheory to the consistency of $S$. For the fixed presentation this is expressed by $\mathbb N\models\Con(S)$.
\end{corollary}

\begin{proof}
If $S$ is inconsistent then by explosion $S\vdash\varphi$ for every $\varphi$, so $\mathrm{NT}(S)$ fails. If $\mathrm{NT}(S)$ fails then $S\vdash 0=1$, so $S$ is inconsistent.
\end{proof}

\begin{remark}
To connect the two settings one may take assertions to be sentences and a single state to support exactly the theorems of $S$. Non-triviality of this support relation then means precisely $\mathrm{NT}(S)$. The determinacy requirement is a separate condition on acts of assertion.
\end{remark}

\subsection{Gödel's Second Theorem as the Engine of Ascension}

\begin{remark}[From metatheoretic necessity to canonical ascent]
	\label{rem:g2-direction}
	Theorem~\ref{thm:retorsion} does not contradict, weaken, or evade $\mathrm{G2}$, and no claim in this paper should be read as doing so. $\mathrm{G2}$ concerns a formal system's capacity to prove its own arithmetised consistency statement; retorsion concerns the conditions under which an assertion is an assertion. The two do not meet: one is a theorem about provability predicates, the other a constraint on admissible contestation. A principle can be necessary for a specified assertion space to admit a determinate assertion in the sense of Theorem~\ref{thm:retorsion} while its arithmetisation remains unprovable in the system it governs, and $\mathrm{Con}(S)$ is precisely such a principle.

Far from being in tension, the two results compose --- provided one does not identify a property with its internal representation.
Corollary~\ref{cor:nt-con} establishes consistency as a \emph{metatheoretic} condition of admissibility: $S$ must be consistent for its single-state support relation to be non-trivial. $\mathrm{G2}$ concerns a different object, the particular arithmetised sentence $\mathrm{Con}(S)=\neg\mathrm{Pr}_S(\ulcorner 0=1\urcorner)$ built from the fixed presentation of Definition~\ref{def:con}, and states that this sentence is not supplied internally. The structure thus requires consistency as a condition of its own admissibility, while the standard arithmetised expression of that condition remains beyond its internal reach --- and $\mathcal{N}(S)=S+\mathrm{Con}(S)$ internalises at the next level what was, one level down, only a metatheoretic requirement. \emph{The internal obstruction determines the external direction.} $\mathrm{G2}$ is the engine of the ascent, not its adversary.
\end{remark}

\subsection{Why Consistency Rather Than Reflection?}

An instance of local reflection for a sentence $\chi$ has the form $\mathrm{Pr}_S(\ulcorner\chi\urcorner)\to\chi$. Taking $\chi$ to be $0=1$ gives, over elementary arithmetic, the consistency sentence of $S$. Uniform reflection also supplies this instance and extends the demand to formulae with free variables. Its role in transfinite progressions is analysed by Feferman~\citep{Feferman1962}.

Theorem~\ref{thm:canonicity}(iii) specifies the minimality at issue. Every deductive extension satisfying the reflection instance for contradiction contains $\mathcal N(S)$, which already proves that instance. Further reflection principles can be studied by specifying a different family in Section~\ref{sec:relative}. The choice of $\mathrm{Con}$ here is dictated by the stated minimality requirement.

\section{Conclusion}

The Nitescence Theorem formalises structural relevance as a comparison between frameworks rather than an intrinsic property of isolated statements. Its canonical realisation $\mathcal{N}(S)=S+\mathrm{Con}(S)$ is the least deductive extension of $S$ proving its internally specified consistency statement (Theorem~\ref{thm:canonicity}); iteration yields a strictly ascending, never complete Turing--Feferman progression (Theorems~\ref{thm:nitescence-ascension} and~\ref{thm:nitescence-relevance}). This operator is classical; the proposed contribution is its characterisation within the relevance relation and the distinction between the canonical successor and the reach of a given progression. Strict growth on the ordinal scale requires the further implication isolated in Theorem~\ref{thm:ordinal-test}.

The distinction between enrichment and rupture concerns the fate of the source theory. A horizontal step retains its theorems. A vertical ascent refutes an earlier commitment on the direct reading and gains relevance on a specified recovery of the earlier questions. The rigidity theorem explains why both readings matter. The claim that an object is a circle may fail while the measured radius of its circular projection remains indispensable.

The statement-relative spectrum extends the comparison to a hypothetical $S+\varphi$ and an independently fixed admissible progression (Theorem~\ref{thm:duality}). The vanishing of its critical coordinate reproduces the original provability question (Theorem~\ref{thm:critical}), while the lower part of the structural footprint may carry additional information, subject to the collapse phenomenon of Proposition~\ref{prop:sigma1-collapse}. The framework therefore specifies both a method of ascent and its limitations: expressive enrichment differs from proof-theoretic strengthening, and canonical succession does not canonically decide every independent sentence.

The consistency progression supplies an indefinitely repeatable horizontal operation. A vertical comparison also requires a reason to identify a given observation across two structures. The logical criteria test a proposed identification. Its justification, like the choice of a projection in the cylinder example, belongs to the domain being studied.

\newpage

The formal realisation is deliberately local to its specified class of effective structures. Its broader philosophical motivation is structural: apparent failure of meaning or coherence in one framework may become intelligible within a more relevant framework, without confusing meta-level interpretation with internal formal consistency. Further work may examine other structural domains and stronger transfinite notation systems.

\section*{Acknowledgements}

The author is particularly grateful to the reviewer at Hexagon\footnote{\href{https://hexagonmath.org}{https://hexagonmath.org}}, whose careful and constructive reading of the manuscript helped refine both the statement and the proof of the main theorem.

Special thanks to OpenAI’s GPT 6.3 Astra for assistance with mathematical formalisation, critical examination of the arguments and editorial preparation. The author takes sole responsibility for the mathematical claims and conclusions.

\begin{center}
	\rule{4cm}{0.2pt}\\
\end{center}

\vspace{1cm}

\begin{center}
	\rule{7cm}{0.2pt}\\
	\rule{4cm}{0.2pt}\\
	\rule{1cm}{0.2pt}\\
	\vspace{1cm}
	\footnotesize{[~END OF DOCUMENT~]}
	
\end{center}

\end{document}